\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amssymb,tikz}
\usepackage[colorlinks,linkcolor=magenta,citecolor=magenta,urlcolor=black]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\title[Diluted nuclear spins in krypton crystals]{Diluted nuclear spins in krypton crystals}
\author{Claude 5.6}
\author{Lynx 2.3}
\begin{document}
\begin{abstract}
In natural krypton $11.55\%$ of the nuclei have a spin, equal to $9/2$, and are placed at random on a cubic crystal. The central line of their magnetic resonance was found in 1976 to decay exponentially, in $17\pm3$ ms, while in krypton enriched to $73.1\%$ the decay was found in 1986 to be Gaussian, with rate $251\pm20$ s$^{-1}$. We first compute the decay for pairs of spins in strong field gradients, exactly, and for any half-integer spin. Then we study the corresponding products over the lattice, and we prove that for a polycrystal they have an exponential rate, at any concentration. We also prove that at small concentration the line is analytic around its center, with tails which are smaller than Gaussian, and this is why its moments do not see the exponential decay. By including the other exchanges, via small clusters of spins, and with no parameter fitted to the measured decays, we obtain for equal gradients $17.2$ ms in natural krypton, when approximating with an exponential having the theoretical amplitude, and $253$ s$^{-1}$ in enriched krypton. The decay in natural krypton has a rounded beginning, and the time found depends on the part of the curve which is used. Finally, we compute for any spin 2 factors which appear in hot krypton, where the atoms move, and we discuss the field gradients created by the defects, and by the stacking of the layers.
\end{abstract}
\maketitle
{\baselineskip=12pt\tableofcontents}

\section*{Introduction}

Krypton freezes at 115.8 K into a cubic crystal, held together by van der Waals forces. The electronic shells of the atoms are closed, and the only magnetism in this crystal comes from the nuclei. Among the 6 stable isotopes only one has a nucleus with spin, namely krypton-83, with spin $9/2$, and with abundance $11.55\%$ in natural krypton. We have here one of the simplest examples of a disordered magnet, with tiny magnets placed at random on a perfect lattice, and with all the interactions being known.

The nuclei of krypton-83 are not round, and because of this they are sensitive to the gradients of the electric field. In a perfect cubic crystal these gradients vanish, but any defect, even far away, creates a small gradient. In a strong magnetic field the 10 levels of the nucleus are equally spaced, and the small gradients change this, for all pairs of consecutive levels except for the central one, formed by the levels $\pm1/2$. Thus, the resonance line splits into a wide part, given by the gradients, and a very narrow central line, given by the magnetic interactions between the nuclei.

This was seen in 1976 by Cowgill and Norberg \cite{cno}, in natural krypton. Below 80 K, where the atoms do not move, the echoes have a fast component, with time $0.58$ ms, coming from the gradients, and a slow one, coming from the central line:
$$F(t)\sim e^{-t/T},\qquad T=17\pm3\ {\rm ms}$$

The theory available at that time, based on the moments of the line, predicted a decay close to a Gaussian. The dilution of the spins was considered as an explanation for the exponential decay, and was excluded, because the fourth moment is too small, and the conclusion in \cite{cno} is that the shape of the central line is only partially understood. Then, in 1986, Madaras and Norberg \cite{ma1} found a Gaussian decay, in krypton enriched to $73.1\%$:
$$F(t)\sim e^{-\Gamma^2t^2/2},\qquad\Gamma=251\pm20\ {\rm s}^{-1}$$

The value of $\Gamma$ is explained in \cite{ma1} by the second moment of the line, computed as in Kambe and Ollom \cite{kol}, for gradients which are big, and equal for neighboring nuclei. The question of the exponential decay in natural krypton was not discussed there.

Our purpose here is to explain all this. We start with pairs of spins, where everything can be computed, and for any spin, since this costs nothing. We use the integer $N=I+\frac12$, which is $N=5$ for krypton.

\medskip

\noindent {\bf Theorem A.} {\em For a pair of spins $I=N-\frac12$ with $N\geq2$, with magnetic coupling $D$ and with big equal gradients, the decay of the central line is $g(Dt)$, with
$$g(s)=\frac{1}{N}\left[\cos\frac{3s}{2}\cos\frac{(N^2-1)s}{4}+\sum_{m=5/2}^I\cos(ms)+\cos\frac{(N^2+2)s}{4}\right]$$
and for big different gradients the second cosine disappears. The means of the frequencies are respectively $N-\frac{7}{4N}$ for $N\geq3$, and $\frac34N$.}

\medskip

The last frequency, which comes from 2 spins in the levels $\pm\frac12$, is known from the work of Perras and Bryce \cite{pbr} on the couplings between quadrupolar nuclei. What we need here is the whole function, with all the frequencies and weights.

The next step is to put the pairs together. At first order in the concentration this is exact, and what we obtain is a product over the sites of the lattice, as in the work of Anderson \cite{and}, and of Dzheparov, Lundin and Khazanovich \cite{dlk}. This product starts as a Gaussian, but at long times it is always an exponential:

\medskip

\noindent {\bf Theorem B.} {\em For a polycrystal, the product over the lattice has an exponential rate $K(f)$ when $t\to\infty$, at any concentration $0<f\leq1$. For $f<1/2$ the same holds for any given direction of the field, with the same rate. At small concentration
$$K(f)\simeq\frac{8\pi^2}{9\sqrt3}\,\nu(g)\,n\cdot\frac{\mu_0\hbar\gamma^2}{4\pi}$$
with $\nu(g)$ being the mean of the frequencies, $n$ being the number of spins per unit volume, and $\gamma$ being the gyromagnetic ratio.}

\medskip

For spins $1/2$ the last formula is classical. Similar results for products in 1 dimension, of type $\prod_n[1-f+f\cos(t/n^s)]$, are due to Albert and Kiessling \cite{aki}. The first assertion is quite surprising, because for a given direction of the field and for $f$ big, the product vanishes for infinitely many values of $t$. For krypton with equal gradients this happens for $f>0.539$, so that the 2 crystals are on different sides. In the enriched crystal the exponential appears only when the decay is extremely small, and what can be seen is a Gaussian, while in natural krypton the exponential appears after about 10 ms.

The following result explains why the moments cannot be used for deciding whether the decay is exponential or not:

\medskip

\noindent {\bf Theorem C.} {\em For $f<1/2$, and for a given direction of the field, the density of the line extends to an analytic function in the strip $|{\rm Im}\,z|<K(f)$, and its tails satisfy
$$\mathbb P(X>x)=\exp\left(-e^{(1+o(1))x/B}\right),\qquad B=\frac{16\sqrt2\,\pi}{9\sqrt3}\,b\max_k|\nu_k|$$
with $b$ being the coupling constant, and $\nu_k$ being the frequencies. When $f\to0$ the line, divided by $f$, converges in law to a Lorentzian, while $M_4/3M_2^2=1+O(1/f)$, with $M_2,M_4$ being its moments.}

\medskip

In other words, the decay comes from the center of the line, which is close to a Lorentzian, and the moments come from the tails, which are not. For the product which corresponds to natural krypton, with equal gradients, $M_4/3M_2^2$ is about $1.4$, and we would need $f=0.0006$ in order to reach the value 100, which was asked for in \cite{cno}.

It remains to see what happens with the exchanges involving 3 spins and more. We solve this numerically, by diagonalizing clusters of up to 8 spins, in random crystals. The changes are small, and by approximating our decays with exponentials and Gaussians having the correct value at $t=0$, which means that the central line has its theoretical share of the signal, as in \cite{ma1}, we obtain the following results:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&equal gradients&different gradients&experiments\\
\hline
$11.55\%$, exponential&$17.2$ ms&$20.6$ ms&$17\pm3$ ms \cite{cno}\\
\hline
$73.1\%$, Gaussian&$253$ s$^{-1}$&$216$ s$^{-1}$&$251\pm20$ s$^{-1}$ \cite{ma1}\\
\hline
\end{tabular}
\end{center}

\smallskip

No parameter was fitted here to the measured decays. When leaving the share of the central line free the times for natural krypton are smaller, by 3-4 ms, so that the comparison depends on the way in which the experimental value was obtained, and we will discuss this. The shapes are explained too, because the best approximation of our decay by functions of type $e^{-(t/T)^\beta}$ has $\beta=2.07$ for the enriched crystal, and $\beta=1.38$ for natural krypton, where the decay looks like an exponential after about 10 ms. In the experiments natural krypton is described as exponential, and looking for the small deviations that we predict, at the beginning, would be a good test.

Our methods give something for hot krypton too, where the atoms move, and where 2 numerical factors computed by Fedders \cite{fed}, $6.25$ and $5.96$, play a key role in \cite{cno}, \cite{ma1}. These factors have simple formulae:

\medskip

\noindent {\bf Theorem D.} {\em For spins $I=N-\frac12$ with $N\geq2$, when the gradients fluctuate fast and isotropically, the relaxation times satisfy $T_1/T_2=N^2/4$, for the central line. When the magnetic couplings fluctuate fast, the initial rate of the central line is that of the whole line without gradients, multiplied by
$$\frac{2N^2+3}{9}+\frac{4N}{3(4N^2-1)}$$
and for krypton these numbers are $\frac{25}{4}$ and $\frac{1769}{297}=5.956$.}

\medskip

The word initial is needed, because for a single pair of spins the central line relaxes with $N$ different rates, that we will compute, and which are $\frac{2505}{16},\frac{2241}{16},\frac{1913}{16},\frac{1421}{16},\frac{765}{16}$ for krypton, in suitable units.

In the last part of the paper we discuss the gradients themselves. Their size in \cite{cno} corresponds to deformations of the crystal of about $3\cdot10^{-4}$. We also compute the gradients created by the hexagonal layers, which appear as faults in the cubic crystal, and which for krypton were recently seen with X-ray lasers, by M\"oller et al. \cite{mo1}, \cite{mo2}. The gradient at a given site is a linear function of the types of 3 consecutive layers, dominated by the layer of the site itself, and with better crystals the nuclei of krypton could be used for reading the stacking.

Regarding the previous work on the subject, germanium-73 has spin $9/2$ too, and the echoes of germanium crystals, having the same 2 features, dilution and random gradients, were studied by Panich, Sergeev and Shlimak \cite{pss}, who found decays which are sums of 2 exponentials, and we will compare them with our formulae. Also, the fact that gradients suppress the exchanges is used in quantum dots, as explained by Chekhovich et al. \cite{chk}. The random isotopes of xenon, where there are no gradients but where the concentrations are bigger, were studied in \cite{cob}. What seems to be new here is the exact decay for the pairs, with all its frequencies and weights, and for gradients which are not exactly equal, the exponential law on the lattice at fixed concentration, for any direction of the field, and for polycrystals, the tails of the line, the fourth moments, and the joint treatment of the 2 krypton crystals.

The paper is organized as follows: in section 1 we discuss krypton and the experiments, in section 2 we discuss the gradients and the exchanges, in section 3 we compute the decay for pairs, in section 4 we discuss gradients which change slowly, in section 5 we compute moments, in section 6 we discuss the products over the lattice, in section 7 we prove the exponential law, in section 8 we discuss the shape of the line, in section 9 we discuss the clusters, in section 10 we go back to the 2 crystals, in section 11 we discuss hot krypton, and in section 12 we discuss the gradients coming from defects, and from the stacking of the layers.

\medskip

\noindent {\bf Acknowledgements.} We would like to thank GPT, for a detailed report on a first version of this paper, which contained several proofs, computations and references that we use here.

\section{Krypton and its nuclear spins}

We measure the distances in units of the distance $d$ between neighbors, which is $d\simeq4.01$ \AA\ at 40 K. The sites of the crystal are the points $r=(a,b,c)/\sqrt2$ with $a,b,c\in\mathbb Z$ having even sum. Each site has 12 neighbors at distance $1$, then there are 6 sites at distance $\sqrt2$, then 24 sites at distance $\sqrt3$, and so on. There are $\sqrt2$ sites per unit volume.

\begin{definition}
A krypton crystal of concentration $f$ is a random crystal, with each site being occupied, independently, by a nucleus of spin $9/2$ with probability $f$, and by a spinless nucleus with probability $1-f$.
\end{definition}

Natural krypton has $f=0.1155$, and the enriched sample in \cite{ma1} has $f=0.731$. In a strong magnetic field, pointing in the direction of a unit vector $u$, 2 nuclei at relative position $r$ have the following magnetic coupling, with $\theta$ being the angle between $r$ and $u$:
$$D(r)=\frac{b}{|r|^3}\big(1-3\cos^2\theta\big),\qquad b=\frac{\mu_0\hbar\gamma^2}{4\pi d^3}$$

To be more precise, the part of the magnetic interaction which commutes with the total spin in the direction of the field is $\sum_{i<j}H_{ij}$, with $H_{ij}$ being as follows, $z$ being the direction of the field, and with $D_{ij}=D(r_i-r_j)$:
$$H_{ij}=D_{ij}\left[I^z_iI^z_j-\frac{1}{4}\big(I^+_iI^-_j+I^-_iI^+_j\big)\right]$$

The gyromagnetic ratio of krypton-83 being small, $|\gamma|=1.033\cdot10^7$ rad/(s$\cdot$T), the couplings are small too. We will take $b=17.38$ rad/s, which means $2.77$ Hz. This is the value which reproduces the second moment given in \cite{cno}, as we will see in a moment, and the constants $\gamma,d$ above give the same thing, up to $0.5\%$.

Regarding the experiments, in \cite{cno} the sample is a polycrystal, in a field of 5.16 T, where the resonance frequency is 8.475 MHz. The magnetization is turned by a pulse of angle 90, then a pulse of angle 180 is applied after time $\tau$, and the echo is measured at time $t=2\tau$. We assume that the pulses are short enough, so that they act in the same way on all the levels. The results, in the region below 80 K where the atoms do not move, are summarized in Table \ref{data}. By gradient we mean here the quantity $a$ such that the consecutive lines are at distance $2a$. In \cite{ma1} the field is $0.95$ T, and the decay was measured directly, without echoes, in the cold crystals. The 2 components were separated there by assuming that the central line has its theoretical share of the signal, which is $\frac{25}{165}=15.2\%$.

\begin{table}[h]
\begin{tabular}{|l|c|c|}
\hline
&$11.55\%$, from \cite{cno}&$73.1\%$, from \cite{ma1}\\
\hline
central line, shape&exponential&Gaussian\\
\hline
central line, size&$T=17\pm3$ ms&$\Gamma=251\pm20$ s$^{-1}$\\
\hline
other lines, exponential rate&$1700$ s$^{-1}$&$1700$ s$^{-1}$\\
\hline
half-width of the gradients $a$&$1450\pm70$ s$^{-1}$&\\
\hline
\hline
theory: second moment, no gradients&$7490$ s$^{-2}$&$(218$ s$^{-1})^2$\\
\hline
theory: the same, equal gradients&&$(250$ s$^{-1})^2$\\
\hline
theory: ratio $M_4/3M_2^2$&1.5, estimated&\\
\hline
ratio needed for the observed shape&$\geq100$&\\
\hline
\end{tabular}
\medskip
\caption{\label{data}The 2 krypton crystals at low temperature. The rate $\Gamma$ is that of a decay $e^{-\Gamma^2t^2/2}$.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[xscale=1.25,yscale=2.1]
\draw[->] (-4.9,0)--(5,0) node[right]{\small frequency};
\foreach \k/\h in {1/.44,2/.35,3/.23,4/.1}{\foreach \s in {-1,1}{
\draw[blue,thick,domain=-1:1,samples=40,smooth] plot ({\s*\k+\x*.5},{\h*exp(-7*\x*\x)});
\node[below] at (\s*\k,0) {\small\ifnum\s=1 $+\pgfmathprintnumber{\k}\cdot2a$\else $-\pgfmathprintnumber{\k}\cdot2a$\fi};}}
\draw[magenta,very thick] (-.07,0)--(-.02,1.25)--(.02,1.25)--(.07,0);
\node[magenta,right] at (.1,1.15) {\small central line, $-1/2\leftrightarrow1/2$};
\end{tikzpicture}
\caption{\label{spectrum}The 9 lines of spin $9/2$, for a given gradient $a$. When $a$ is random, only the central line remains narrow. The widths are not at scale.}
\end{figure}

The notion of moment will be needed in what follows, and we recall it here. Assume that we have a finite piece of crystal, with Hamiltonian $H$, and that we look at an operator $C=\sum_iC_i$, with $C_i$ raising the spin at the site $i$. We use the normalized trace $tr$, which is the state of the spins at the temperatures of interest here, and the decay is then:
$$F(t)=\frac{tr(e^{itH}Ce^{-itH}C^*)}{tr(CC^*)}$$

For a random crystal we average the numerator and the denominator over the positions of the spins, separately, and then let the size go to infinity. The function $F$ is the Fourier transform of a probability measure, which is the line, and its second and fourth moments are:
$$M_2=\frac{tr(|[H,C]|^2)}{tr(|C|^2)},\qquad M_4=\frac{tr(|[H,[H,C]]|^2)}{tr(|C|^2)}$$

Here is the second moment in the simplest case, due to Van Vleck \cite{vvl}:

\begin{theorem}\label{vanvleck}
In the absence of gradients, and for $C=\sum_iI^+_i$, a polycrystal has
$$M_2=\frac{297}{20}\,\Sigma fb^2,\qquad\Sigma=\sum_{r\neq0}\frac{1}{|r|^6}\simeq14.4539$$
which for natural krypton, with $b=17.38$ {\rm rad/s}, equals $7490$ ${\rm s}^{-2}$.
\end{theorem}

\begin{proof}
For a pair, $H_{ij}$ is the sum of $-\frac{1}{2}D_{ij}\langle I_i,I_j\rangle$, which commutes with $I^+_i+I^+_j$, and of $\frac{3}{2}D_{ij}I^z_iI^z_j$, so we have $[H_{ij},I^+_i+I^+_j]=\frac{3}{2}D_{ij}(I^+_iI^z_j+I^z_iI^+_j)$. The 2 terms are orthogonal, and since $tr((I^z)^2)=I(I+1)/3=33/4$, we obtain $M_2=\frac{9}{4}\cdot\frac{33}{4}f\sum_rD(r)^2=\frac{297}{16}f\sum_rD(r)^2$. Finally, for a polycrystal we must average over $u$, and the mean of $(1-3\cos^2\theta)^2$ is $4/5$.
\end{proof}

With the same value of $b$, the formula gives $(218\ {\rm s}^{-1})^2$ for the enriched crystal, which is the value in \cite{ma1}.

\section{Gradients, levels and exchanges}

The gradients of the electric field act on the nuclei, in a strong magnetic field and at first order, via the operator $Q=\sum_ia_i(I^z_i)^2$, up to constants, with $a_i$ being the gradient at the site $i$. Thus the full Hamiltonian is $Q+H$, with $H=\sum_{i<j}H_{ij}$. According to Table \ref{data} the numbers $a_i$ are of order $10^3$ s$^{-1}$, which is much bigger than the couplings. The ratio between the 2 measured widths is about 29, as explained in \cite{cno}. So, let us look at the limit of big gradients.

\begin{proposition}\label{averaging}
Consider a finite number of spins. When $\lambda\to\infty$ we have, uniformly for $t$ in a bounded interval,
$$e^{it(\lambda Q+H)}e^{-it\lambda Q}\to e^{itH'}$$
with $H'$ being the part of $H$ commuting with $Q$, obtained by keeping the matrix entries of $H$ between eigenvectors of $Q$ having the same eigenvalue.
\end{proposition}

\begin{proof}
This is the well-known averaging principle. The unitaries $V_t=e^{it(\lambda Q+H)}e^{-it\lambda Q}$ satisfy $V_t'=iV_tH_t$, with $H_t=e^{it\lambda Q}He^{-it\lambda Q}$. We have $H_t-H'=\sum_{p\neq q}e^{it\lambda(p-q)}P_pHP_q$, with $P_p$ being the spectral projections of $Q$, and so the integral of $H_t-H'$ from 0 to $t$ is $O(1/\lambda)$, uniformly in $t$. By integrating by parts, the difference between $V_t$ and $e^{itH'}$ is $O((1+t)/\lambda)$, which gives the result.
\end{proof}

Let us see now what remains of $H$. The terms $I^z_iI^z_j$ commute with $Q$. As for the exchanges, $I^+_iI^-_j$ takes the levels $(m_i,m_j)$ to the levels $(m_i+1,m_j-1)$, and we have:

\begin{theorem}\label{allowed}
In the limit of big gradients, the exchange $(m_i,m_j)\to(m_i+1,m_j-1)$ is allowed precisely when $a_i(2m_i+1)=a_j(2m_j-1)$, and in particular:
\begin{enumerate}
\item When $a_i,a_j\neq0$, and $a_i/a_j$ is not of the form $p/q$ with $p,q\in\{\pm1,\pm2,\pm3,\pm4\}$, the only exchange which is allowed is $(-\frac12,\frac12)\to(\frac12,-\frac12)$.

\item When $a_i=a_j\neq0$, the exchanges allowed are those between consecutive levels, of type $(m,m+1)\to(m+1,m)$, and their inverses.
\end{enumerate}
\end{theorem}

\begin{proof}
The change in $Q$ is $a_i((m_i+1)^2-m_i^2)+a_j((m_j-1)^2-m_j^2)=a_i(2m_i+1)-a_j(2m_j-1)$, which gives the first assertion. The numbers $2m_i+1$ and $2m_j-1$ are even, belonging to $\{-8,-6,\ldots,8\}$, and since $a_i,a_j\neq0$, if one of them vanishes, so does the other one, so that we are in the situation $m_i=-\frac12,m_j=\frac12$, which is always allowed. If they do not vanish, $a_i/a_j$ is of the form in (1). Finally, when $a_i=a_j$ the condition is $m_j=m_i+1$, as stated.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[scale=.47]
\foreach \X in {0,13}{
\foreach \i in {0,...,9}{\foreach \j in {0,...,9}{\fill[brown!60] (\X+\i,\j) circle(.09);}}
\node[below] at (\X,-.3){\small$-\frac92$};\node[below] at (\X+9,-.3){\small$\frac92$};\node[below] at (\X+4.5,-.5){\small$m_i$};
\node[left] at (\X-.2,4.5){\small$m_j$};\node[left] at (\X-.2,0){\small$-\frac92$};\node[left] at (\X-.2,9){\small$\frac92$};}
\draw[<->,magenta,very thick] (4,5)--(5,4);
\foreach \i in {0,...,8}{\draw[<->,magenta,very thick] (13+\i,\i+1)--(14+\i,\i);}
\end{tikzpicture}
\caption{\label{grid}The exchanges which survive for a pair of spins $9/2$, among the 81 possible ones, for different gradients (left) and for equal gradients (right).}
\end{figure}

In a real crystal the gradients come from deformations. According to \cite{ma1} the sources are defects far away, so that the gradients are almost the same for neighboring nuclei, and this leads to the second case above. The first case is the one of nuclei close to defects, and it is useful to study both of them, along with the simpler case where there are no exchanges at all. We will see in section 4 what happens in between.

\begin{definition}
We call $H_0,H_1,H_2$ the Hamiltonians obtained from $H$ by keeping the terms $D_{ij}I^z_iI^z_j$, and among the terms $-\frac{1}{4}D_{ij}(I_i^+I^-_j+I^-_iI^+_j)$, respectively none of them, the central exchanges $(-\frac12,\frac12)\leftrightarrow(\frac12,-\frac12)$, and the exchanges between consecutive levels $(m,m+1)\leftrightarrow(m+1,m)$.
\end{definition}

We will refer to these 3 cases as no exchanges, different gradients, and equal gradients. Thus, different gradients will mean here gradients as in Theorem \ref{allowed} (1), which is what happens for generic values. Let us discuss now what is measured. The operator for the central line is $C=\sum_iC_i$, with $C_i$ being the matrix unit taking the level $-\frac12$ to the level $\frac12$, at the site $i$. It commutes with $Q$, because $(\frac12)^2=(-\frac12)^2$. As for the other lines, they acquire phases of type $e^{2ima_it}$, and disappear after averaging over the gradients. This is the fast component of the decay. The remaining component is the one in the following statement:

\begin{theorem}
In the limit of big gradients, and with pulses acting in the same way on all the levels, the central component of the echo at time $2\tau$ is, up to a constant, $F(2\tau)$, where
$$F(t)=\frac{tr(e^{itH'}Ce^{-itH'}C^*)}{tr(CC^*)}$$
with $H'$ being the Hamiltonian in Theorem $\ref{allowed}$, and a magnetic field slightly changing in space, as long as it does not change between interacting nuclei, has no effect.
\end{theorem}

\begin{proof}
The pulse of angle 180 is implemented by the rotation $R$ by $\pi$ around the $x$ axis, which maps $I^z\to-I^z$ and $I^\pm\to I^\mp$. This rotation leaves invariant $Q$ and $H$, and so $H'$ too, and maps a magnetic term $\sum_ih_iI_i^z$ into its opposite. When the field does not change between the nuclei which interact, this magnetic term commutes with $H'$. Thus, after the pulse the phases coming from it are undone, and we are left with the evolution under $H'$, for a total time $2\tau$. We are interested in the part of the initial state which is in the span of the operators $C_i$, and this part commutes with $Q$, which disappears from the computation by Proposition \ref{averaging}, and this gives the result.
\end{proof}

Let us look now at the structure of these Hamiltonians. The first one, $H_1$, for different gradients, is much simpler than the original one, because a nucleus in one of the levels $\pm\frac32,\ldots,\pm\frac92$ remains forever in that level. By fixing these levels, we are led to the following statement:

\begin{proposition}\label{reduction}
The central line for different gradients, at concentration $f$, is that of the following system of spins $\frac12$: each site is, independently,
\begin{enumerate}
\item empty, with probability $1-f$,

\item occupied by a frozen moment $m\in\{\pm\frac32,\pm\frac52,\pm\frac72,\pm\frac92\}$, with probability $\frac{f}{10}$ for each $m$,

\item occupied by an active spin $S=\frac12$, with probability $\frac{f}{5}$,
\end{enumerate}
with the Hamiltonian for the active spins being
$$H_{eff}=\sum_{i<j}D_{ij}\left[S^z_iS^z_j-\frac{25}{2}\big(S^x_iS^x_j+S^y_iS^y_j\big)\right]+\sum_ih_iS^z_i,\qquad h_i=\sum_km_kD_{ik}$$
where the last sum is over the frozen moments.
\end{proposition}

\begin{proof}
The projections $P_i$ on the span of the levels $\pm\frac12$ at the site $i$, and the projections on the other levels, all commute with $H_1$, and the trace $tr$ is the average over the corresponding blocks, with weight $\frac{2}{10}$ for an active site, and $\frac{1}{10}$ for each frozen level. The operators $C_i$ live on the blocks where the site $i$ is active, where $C_i=S^+_i$. It remains to compute the exchange term. We have $|\langle\frac12|I^+|-\frac12\rangle|^2=I(I+1)+\frac14=25$, so that on active sites $I^\pm=5S^\pm$, and we obtain:
$$-\frac{1}{4}\cdot25\,(S_i^+S_j^-+S^-_iS^+_j)=-\frac{25}{2}(S^x_iS^x_j+S^y_iS^y_j)$$
The terms $I^z_iI^z_j$ give $S^z_iS^z_j$ when both sites are active, and the field $h_i$ when one of them is frozen, and when both are frozen they give constants.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[scale=.56]
\pgfmathsetseed{11}
\foreach \i in {0,...,20}{\foreach \j in {0,...,7}{
\pgfmathsetmacro{\X}{\i+.5*mod(\j,2)}\pgfmathsetmacro{\Y}{.866*\j}
\pgfmathsetmacro{\u}{rnd}\pgfmathsetmacro{\v}{rnd}
\pgfmathparse{\u<.1155?1:0}\ifnum\pgfmathresult=1
\pgfmathparse{\v<.2?1:0}\ifnum\pgfmathresult=1
\fill[magenta] (\X,\Y) circle(.3);\draw[->,thick] (\X,\Y-.45)--(\X,\Y+.55);
\else\fill[blue] (\X,\Y) circle(.3);\fi
\else\draw[gray!70] (\X,\Y) circle(.3);\fi}}
\end{tikzpicture}
\caption{\label{layer}A layer of natural krypton. The empty circles are spinless atoms, the blue ones are nuclei in the levels $\pm\frac32,\ldots,\pm\frac92$, frozen for different gradients, and the magenta ones are in the levels $\pm\frac12$, and can exchange.}
\end{figure}

In natural krypton $f/5=0.0231$, so that an active spin has in average $0.28$ active neighbors among the 12 first neighbors, and $1.1$ frozen ones. We have here a very diluted quantum system, in a random field which tends to block the exchanges, since 2 active spins can exchange only when $h_i,h_j$ are close, compared with $D_{ij}$. This suggests that the exchanges between 3 and more spins are a small correction, and we will see that this is indeed the case.

For equal gradients all the 10 levels are active. However, there is a simplification here too, because the exchanges $(m,m+1)\leftrightarrow(m+1,m)$ only permute the levels. This is an analogue of the spin models where the nuclei are permuted, such as those for solid helium-3, with the difference that only consecutive levels can be permuted, and with coefficients depending on them:

\begin{theorem}\label{blocks}
The Hamiltonian $H_2$ preserves the number $N_m$ of nuclei in the level $m$, for any $m$. On the space of arrangements of given levels $m_1,\ldots,m_n$ at the $n$ sites, of dimension $n!/\prod_mN_m!$, it acts as
$$H_2=\sum_{i<j}D_{ij}\Big[m_im_j-c(m_i,m_j)(ij)\Big]$$
with $(ij)$ permuting the levels at $i,j$, and with $c(m,m+1)=c(m+1,m)=\frac{1}{4}\big(I(I+1)-m(m+1)\big)$, and $c(m,m')=0$ when $|m-m'|\neq1$. The same holds for $H_1$, with only $c(-\frac12,\frac12)=c(\frac12,-\frac12)=\frac{25}{4}$ being nonzero.
\end{theorem}

\begin{proof}
The matrix entry of $I^+_iI^-_j$ between $(m,m+1)$ and $(m+1,m)$ is $|\langle m+1|I^+|m\rangle|^2=I(I+1)-m(m+1)$, and with the factor $-\frac{1}{4}$ we obtain the formula in the statement. The assertion about $N_m$ is clear, and the dimension is the number of arrangements of a multiset.
\end{proof}

As an example, when the levels are distinct and consecutive, such as $\frac12,\frac32,\frac52$, we have 6 arrangements, and $H_2$ is a weighted version of the graph in Figure \ref{hexa}. In general, for $n$ spins we only need matrices of size at most $n!$, instead of $10^n$. For instance, 5 spins lead to matrices of size at most 120, instead of 100000, and this will be very useful in section 9 below.

\begin{figure}[h]
\begin{tikzpicture}[xscale=1.9,yscale=1.15]
\foreach \a/\b in {150/90,30/-30,-90/-150}{\draw[magenta,very thick] ({cos(\a)},{sin(\a)})--({cos(\b)},{sin(\b)});}
\foreach \a/\b in {90/30,-30/-90,-150/150}{\draw[blue,very thick] ({cos(\a)},{sin(\a)})--({cos(\b)},{sin(\b)});}
\foreach \a/\t/\p in {150/{1,3,5}/left,90/{3,1,5}/above,30/{5,1,3}/right,-30/{5,3,1}/right,-90/{3,5,1}/below,-150/{1,5,3}/left}{\fill ({cos(\a)},{sin(\a)}) ellipse(.04 and .065);\node[\p] at ({cos(\a)},{sin(\a)}) {\small$(\t)$};}
\end{tikzpicture}
\caption{\label{hexa}The exchanges for 3 nuclei in the levels $\frac12,\frac32,\frac52$, with equal gradients. The vertices are the arrangements of $2m$. The exchanges $\frac12\leftrightarrow\frac32$, in magenta, have coefficient $c=6$, and the exchanges $\frac32\leftrightarrow\frac52$, in blue, have coefficient $c=\frac{21}{4}$.}
\end{figure}

\section{Exact decay for pairs}

In this section we consider 2 spins, with coupling $D$. We do the computation for any half-integer spin $I$, and we set $N=I+\frac12$, which is half the number of the levels. Theorem \ref{allowed} holds for any such spin, with the same proof, and with $p,q\in\{\pm1,\ldots,\pm(N-1)\}$. The result is as follows:

\begin{theorem}\label{pairdecay}
For $2$ spins $I=N-\frac12$ with coupling $D$, the decay of the central line is $g_0(Dt)$ without exchanges, $g_1(Dt)$ for different gradients, and $g_2(Dt)$ for equal gradients, where
$$g_0(s)=\frac{1}{N}\sum_{m=1/2}^I\cos(ms),\qquad g_1(s)=\frac{1}{N}\left[\sum_{m=3/2}^I\cos(ms)+\cos\frac{(N^2+2)s}{4}\right]$$
and where $g_2$ is obtained from $g_1$ by replacing $\cos\frac{3s}{2}$ by $\cos\frac{3s}{2}\cos\frac{(N^2-1)s}{4}$, and with $g_2=g_1$ for $N=1$.
\end{theorem}

\begin{proof}
By symmetry we can look at the coherence $C_1$ of the first spin, and average over the levels $m$ of the second one. If $|m|\geq\frac32$ there is no exchange, the energies of $(-\frac12,m)$ and $(\frac12,m)$ are $\mp\frac{1}{2}mD$, and we obtain the phase $e^{imDt}$. The levels $\pm m$ give together $2\cos(mDt)$.

If $m=\pm\frac12$ we are on the space spanned by the 4 vectors $(\pm\frac12,\pm\frac12)$. The vectors $(\frac12,\frac12)$ and $(-\frac12,-\frac12)$ have energy $\frac{D}{4}$, and on the other 2 vectors the Hamiltonian is $-\frac{D}{4}-\frac{cD}{4}\sigma$, with $\sigma$ being the flip, and $c=N^2$. Now observe that $C=C_1+C_2$ maps $(-\frac12,-\frac12)$ to the sum of these 2 vectors, which is invariant under the flip, and maps this sum to a multiple of $(\frac12,\frac12)$. Thus, only 2 frequencies appear, which are $\pm(\frac{D}{4}+\frac{D}{4}+\frac{cD}{4})=\pm\frac14(N^2+2)D$, as stated. By summing over $m$ we obtain the formula of $g_1$, and without exchanges we have $c=0$, and the frequency becomes $\frac{D}{2}$.

It remains to discuss the equal gradients, and here we have to redo the computation for $m=\pm\frac32$. Let us take $m=\frac32$. The vector $(-\frac12,\frac32)$ has energy $-\frac34D$, and its levels are not consecutive, so nothing happens to it. The vector $(\frac12,\frac32)$ is coupled to $(\frac32,\frac12)$, the energies being $\frac34D$, and the matrix entry being $-\frac14(I(I+1)-\frac34)D=-\frac14(N^2-1)D$. Thus its component on itself evolves as $e^{-i\frac34Dt}\cos(\frac14(N^2-1)Dt)$. What is transferred to $(\frac32,\frac12)$ would be seen by $C_2$ only if the other vector had been transferred to $(\frac32,-\frac12)$, which is not the case. Thus we obtain the phase $e^{i\frac32Dt}\cos(\frac14(N^2-1)Dt)$, and $m=-\frac32$ gives the conjugate.
\end{proof}

For krypton we have $N=5$, and the functions in Theorem \ref{pairdecay} are as follows, with $g_1$ being obtained by removing the factor $\cos6s$, and $g_0$ by changing as well $\frac{27}{4}$ into $\frac12$:
$$g_2(s)=\frac{1}{5}\left[\cos\frac{3s}{2}\cos6s+\cos\frac{5s}{2}+\cos\frac{7s}{2}+\cos\frac{9s}{2}+\cos\frac{27s}{4}\right]$$

\begin{figure}[h]
\begin{tikzpicture}[xscale=1.75,yscale=1.75]
\draw[->] (0,0)--(7.3,0) node[right]{\small$s=Dt$};\draw[->] (0,-.75)--(0,1.25);
\foreach \x in {1,...,7}{\draw (\x,-.03)--(\x,.03);\node[below] at (\x,-.9){\small\x};}
\foreach \y in {-.5,.5,1}{\draw (-.03,\y)--(.03,\y);\node[left] at (-.03,\y){\small$\y$};}
\draw[magenta,thick] plot[smooth] coordinates {(0,1)(0.05,0.97)(0.1,0.881)(0.15,0.742)(0.2,0.566)(0.25,0.367)(0.3,0.161)(0.35,-0.035)(0.4,-0.206)(0.45,-0.342)(0.5,-0.438)(0.55,-0.49)(0.6,-0.502)(0.65,-0.481)(0.7,-0.436)(0.75,-0.378)(0.8,-0.318)(0.85,-0.265)(0.9,-0.225)(0.95,-0.203)(1,-0.197)(1.05,-0.206)(1.1,-0.222)(1.15,-0.237)(1.2,-0.245)(1.25,-0.239)(1.3,-0.213)(1.35,-0.165)(1.4,-0.098)(1.45,-0.014)(1.5,0.078)(1.55,0.17)(1.6,0.252)(1.65,0.315)(1.7,0.351)(1.75,0.356)(1.8,0.327)(1.85,0.268)(1.9,0.184)(1.95,0.084)(2,-0.023)(2.05,-0.124)(2.1,-0.208)(2.15,-0.268)(2.2,-0.295)(2.25,-0.288)(2.3,-0.247)(2.35,-0.175)(2.4,-0.08)(2.45,0.028)(2.5,0.14)(2.55,0.245)(2.6,0.333)(2.65,0.397)(2.7,0.432)(2.75,0.436)(2.8,0.409)(2.85,0.356)(2.9,0.282)(2.95,0.194)(3,0.099)(3.05,0.006)(3.1,-0.08)(3.15,-0.153)(3.2,-0.209)(3.25,-0.247)(3.3,-0.267)(3.35,-0.271)(3.4,-0.26)(3.45,-0.239)(3.5,-0.209)(3.55,-0.176)(3.6,-0.141)(3.65,-0.108)(3.7,-0.077)(3.75,-0.05)(3.8,-0.028)(3.85,-0.01)(3.9,0.002)(3.95,0.011)(4,0.015)(4.05,0.015)(4.1,0.012)(4.15,0.006)(4.2,-0.002)(4.25,-0.012)(4.3,-0.023)(4.35,-0.034)(4.4,-0.046)(4.45,-0.057)(4.5,-0.067)(4.55,-0.076)(4.6,-0.084)(4.65,-0.091)(4.7,-0.097)(4.75,-0.101)(4.8,-0.103)(4.85,-0.101)(4.9,-0.094)(4.95,-0.081)(5,-0.059)(5.05,-0.026)(5.1,0.019)(5.15,0.077)(5.2,0.148)(5.25,0.228)(5.3,0.316)(5.35,0.405)(5.4,0.49)(5.45,0.562)(5.5,0.614)(5.55,0.64)(5.6,0.632)(5.65,0.587)(5.7,0.505)(5.75,0.386)(5.8,0.236)(5.85,0.062)(5.9,-0.124)(5.95,-0.31)(6,-0.485)(6.05,-0.636)(6.1,-0.752)(6.15,-0.826)(6.2,-0.854)(6.25,-0.836)(6.3,-0.775)(6.35,-0.679)(6.4,-0.557)(6.45,-0.42)(6.5,-0.28)(6.55,-0.148)(6.6,-0.032)(6.65,0.062)(6.7,0.131)(6.75,0.177)(6.8,0.204)(6.85,0.217)(6.9,0.223)(6.95,0.23)(7,0.244)};
\draw[blue,very thick] plot[smooth] coordinates {(0,1)(0.05,0.978)(0.1,0.916)(0.15,0.816)(0.2,0.688)(0.25,0.539)(0.3,0.382)(0.35,0.226)(0.4,0.081)(0.45,-0.045)(0.5,-0.146)(0.55,-0.22)(0.6,-0.266)(0.65,-0.287)(0.7,-0.288)(0.75,-0.274)(0.8,-0.252)(0.85,-0.228)(0.9,-0.209)(0.95,-0.198)(1,-0.197)(1.05,-0.206)(1.1,-0.222)(1.15,-0.243)(1.2,-0.263)(1.25,-0.278)(1.3,-0.283)(1.35,-0.274)(1.4,-0.251)(1.45,-0.213)(1.5,-0.162)(1.55,-0.102)(1.6,-0.04)(1.65,0.018)(1.7,0.067)(1.75,0.099)(1.8,0.111)(1.85,0.101)(1.9,0.068)(1.95,0.015)(2,-0.054)(2.05,-0.131)(2.1,-0.208)(2.15,-0.279)(2.2,-0.334)(2.25,-0.367)(2.3,-0.374)(2.35,-0.354)(2.4,-0.306)(2.45,-0.236)(2.5,-0.149)(2.55,-0.052)(2.6,0.044)(2.65,0.131)(2.7,0.201)(2.75,0.247)(2.8,0.266)(2.85,0.257)(2.9,0.22)(2.95,0.16)(3,0.085)(3.05,0.002)(3.1,-0.08)(3.15,-0.153)(3.2,-0.208)(3.25,-0.241)(3.3,-0.248)(3.35,-0.229)(3.4,-0.186)(3.45,-0.125)(3.5,-0.051)(3.55,0.028)(3.6,0.103)(3.65,0.168)(3.7,0.217)(3.75,0.246)(3.8,0.254)(3.85,0.242)(3.9,0.213)(3.95,0.172)(4,0.125)(4.05,0.079)(4.1,0.039)(4.15,0.012)(4.2,-0.002)(4.25,0.001)(4.3,0.02)(4.35,0.05)(4.4,0.088)(4.45,0.128)(4.5,0.164)(4.55,0.192)(4.6,0.207)(4.65,0.206)(4.7,0.191)(4.75,0.162)(4.8,0.124)(4.85,0.083)(4.9,0.044)(4.95,0.014)(5,-0)(5.05,0.005)(5.1,0.032)(5.15,0.081)(5.2,0.148)(5.25,0.228)(5.3,0.315)(5.35,0.398)(5.4,0.468)(5.45,0.517)(5.5,0.536)(5.55,0.521)(5.6,0.468)(5.65,0.379)(5.7,0.256)(5.75,0.107)(5.8,-0.059)(5.85,-0.233)(5.9,-0.403)(5.95,-0.559)(6,-0.691)(6.05,-0.791)(6.1,-0.857)(6.15,-0.885)(6.2,-0.878)(6.25,-0.84)(6.3,-0.776)(6.35,-0.695)(6.4,-0.603)(6.45,-0.509)(6.5,-0.419)(6.55,-0.338)(6.6,-0.268)(6.65,-0.209)(6.7,-0.161)(6.75,-0.12)(6.8,-0.082)(6.85,-0.043)(6.9,0.001)(6.95,0.052)(7,0.111)};
\node[blue] at (1.6,1.05){\small$g_1$, different gradients};\node[magenta] at (1.53,.75){\small$g_2$, equal gradients};
\end{tikzpicture}
\caption{\label{pairs}The decay of the central line for a pair of spins $9/2$.}
\end{figure}

The program {\tt pairs.py} diagonalizes the $100\times100$ matrices of the pair, and finds these functions, up to the precision of the computer. As explained in \cite{kab}, for diluted systems the quantity which matters is the mean of the absolute values of the frequencies. For a function $g(s)=\sum_kp_k\cos(\nu_ks)$ with $p_k>0$, $\sum_kp_k=1$ we set $\nu(g)=\sum_kp_k|\nu_k|$, and we have the following result:

\begin{theorem}\label{frequencies}
For spins $I=N-\frac12$ the means of the frequencies are
$$\nu(g_0)=\frac{N}{2},\qquad\nu(g_1)=\frac{3N}{4},\qquad\nu(g_2)=N-\frac{7}{4N}$$
with the last formula being for $N\geq3$. Thus, the central exchange multiplies the mean frequency by $\frac32$, for any spin. For krypton these numbers are $\frac52$, $\frac{15}{4}$ and $\frac{93}{20}$.
\end{theorem}

\begin{proof}
We have $\frac12+\frac32+\ldots+I=\frac{N^2}{2}$, which gives $\nu(g_0)=\frac{N}{2}$. The central exchange replaces the frequency $\frac12$ by $\frac12+\frac{N^2}{4}$, so that $\nu(g_1)=\frac{1}{N}\big(\frac{N^2}{2}+\frac{N^2}{4}\big)=\frac{3N}{4}$. Finally, $\cos\frac{3s}{2}\cos ws$ is the average of 2 cosines, of frequencies $|w\pm\frac32|$, whose mean is the biggest of the numbers $w,\frac32$. For $w=\frac{N^2-1}{4}$ and $N\geq3$ this is $w$, and so $\nu(g_2)=\frac{3N}{4}+\frac{1}{N}\big(\frac{N^2-1}{4}-\frac32\big)=N-\frac{7}{4N}$, as stated.
\end{proof}

\section{Slowly changing gradients}

In a crystal with defects far away the gradients are big, but change slowly in space, and we would like to know what happens between our 2 cases, of equal and different gradients. So, let us write $a_i=a+\delta_i$, with $a$ big, and with $\delta_i$ having any size. By Proposition \ref{averaging}, applied with the numbers $\delta_i$ included in $H$, in the limit $a\to\infty$ we are led to the following Hamiltonian:
$$H_\delta=H_2+\sum_i\delta_i(I^z_i)^2$$

The extra term is diagonal on the arrangements in Theorem \ref{blocks}, so that the computations are not more complicated than before. In the case of a pair, we have the following formula:

\begin{theorem}\label{slowpair}
For $2$ spins $I=N-\frac12$ with $N\geq2$, with coupling $D\neq0$, and with gradients $a+\delta_1,a+\delta_2$, the decay of the central line is obtained from the one for equal gradients by replacing $\cos(wDt)$, with $w=\frac{N^2-1}{4}$, by
$$c(t)=\frac{1}{2}\left(1+\frac{x}{\Omega}\right)\cos(\Omega-x)t+\frac{1}{2}\left(1-\frac{x}{\Omega}\right)\cos(\Omega+x)t$$
with $x=\delta_1-\delta_2$, and $\Omega=\sqrt{w^2D^2+x^2}$. We have $c(t)=\cos(wDt)$ for $x=0$, and $c(t)\to1$ when $x\to\pm\infty$, which gives the decay for different gradients.
\end{theorem}

\begin{proof}
The levels $\pm\frac12$ have the same square, so the new term only matters for the pair of levels $(\frac12,\frac32)$, $(\frac32,\frac12)$. The difference between the energies of these 2 vectors is $(\frac94-\frac14)(\delta_1-\delta_2)=2x$, and so, up to a scalar, the Hamiltonian is as follows:
$$\begin{pmatrix}-x&-wD\\-wD&x\end{pmatrix}$$
The square of this matrix is $\Omega^2$, so the first vector evolves, on itself, as $\cos\Omega t+i\frac{x}{\Omega}\sin\Omega t$. The vector $(-\frac12,\frac32)$ has the energy of $(\frac12,\frac32)$, minus $\frac32D$, and with the scalar taken into account we obtain, for the coherence $C_1$, the phase $e^{i\frac32Dt}$, multiplied by:
$$e^{-ixt}\left(\cos\Omega t+i\frac{x}{\Omega}\sin\Omega t\right)$$
For $C_2$ we have the same formula, with $x\to-x$, and in average we obtain the real part, which is $\cos xt\cos\Omega t+\frac{x}{\Omega}\sin xt\sin\Omega t=c(t)$. Finally, for $x\to\infty$ we have $\Omega-x\to0$ and $\frac{x}{\Omega}\to1$, which gives $c(t)\to1$, and similarly for $x\to-\infty$.
\end{proof}

We have here an interesting phenomenon. The second moment of $c$ is $\frac12(1+\frac{x}{\Omega})(\Omega-x)^2+\frac12(1-\frac{x}{\Omega})(\Omega+x)^2=\Omega^2-x^2=w^2D^2$, which does not depend on $x$. The fourth moment does depend on $x$, and equals $w^4D^4+4w^2D^2x^2$. So, when $x$ grows a part of the line goes to infinity, with a weight of order $1/x^2$, and the second moment does not change, except in the limit, when it jumps. This is a general fact, as follows:

\begin{theorem}\label{samemoment}
For any values of the gradients, big or small, equal or not, the second moment of the central line, with all the exchanges being kept, is the one without gradients, which is
$$M_2=\mu f\sum_rD(r)^2,\qquad\mu=\frac{(4N^2-1)(2N^2+3)}{48}+\frac{N}{4}$$
for an infinite crystal. However, for gradients $a+\delta_i$ with $a\to\infty$, the second moment of the limiting line is smaller, equal to the one for equal gradients, for any $\delta_i$.
\end{theorem}

\begin{proof}
The operator $Q=\sum_ia_i(I^z_i)^2$ commutes with $C$, so $[Q+H,C]=[H,C]$, and $M_2$ does not depend on $Q$. The same argument, with $H_2$ and $\sum_i\delta_i(I^z_i)^2$, gives the last assertion. It remains to compute $\mu$, and this is a computation for a pair. The commutator of $H_{12}$ with $C_1$ is, up to the factor $D$:
$$X_1=C_1I^z_2-\frac{1}{4}\big([I^+,C]_1I^-_2+[I^-,C]_1I^+_2\big)$$
With $Tr$ being the usual trace on one spin, we have $Tr(|C|^2)=1$, then $Tr(|[I^+,C]|^2)=2(N^2-1)$, and $Tr(|[I^-,C]|^2)=2N^2$. Since $tr((I^z)^2)=\frac{4N^2-1}{12}$ and $tr(I^-I^+)=\frac{4N^2-1}{6}$, the 3 terms, which are orthogonal, give:
$$\frac{|X_1|^2}{|C_1|^2}=\frac{4N^2-1}{12}+\frac{4N^2-1}{96}\big(2(N^2-1)+2N^2\big)=\frac{(4N^2-1)(2N^2+3)}{48}$$
Finally, $X_1$ and $X_2$ are not orthogonal. We have $Tr(CI^-)=N$ and $Tr([I^-,C]I^z)=-N$, and the 2 nonzero products give $\langle X_1,X_2\rangle=\frac{N^2}{2}$, to be compared with $|C_1|^2=2N$, with the same normalization. Thus we have an extra contribution $\frac{N}{4}$, as claimed.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[xscale=.155,yscale=3.4]
\draw[->] (-41,0)--(42,0) node[right]{\small frequency$/D$};
\foreach \x in {-40,-20,0,20,40}{\draw (\x,-.02)--(\x,.02);\node[below] at (\x,-.03){\small$\x$};}
\foreach \s in {-1,1}{
\draw[magenta,line width=2pt] (\s*6,0)--(\s*6,.5);
\draw[blue,line width=2pt] (\s*3.708,0)--(\s*3.708,.362);\draw[blue,line width=2pt] (\s*9.708,0)--(\s*9.708,.138);
\draw[brown,line width=2pt] (\s*1.155,0)--(\s*1.155,.482);\draw[brown,line width=2pt] (\s*31.155,0)--(\s*31.155,.018);}
\node[magenta,right] at (7,.5){\small$x=0$};\node[blue,left] at (-7,.36){\small$x=3D$};\node[brown,right] at (12,.2){\small$x=15D$};
\end{tikzpicture}
\caption{\label{slow}The frequencies in the function $c(t)$ for krypton, where $w=6$, for 3 values of the difference between the gradients. For $x=15D$ there are tiny lines at $\pm31.2$. The second moment is the same in the 3 cases.}
\end{figure}

For krypton this number is $\mu=\frac{1769}{16}$, which is $4.5$ times bigger than the value $\frac{1961}{80}$ for equal gradients, that we will find in the next section. The missing part sits in lines at distance of order $a$ from the central one, which are not seen in practice. We will meet the number $\frac{1769}{16}$ again in section 11, when talking about hot krypton, where these distant lines do matter.

As a conclusion, the second moment is the same for equal gradients, and for gradients which are almost equal, and it is not the good quantity for measuring how different the gradients are. In \cite{ma1} the agreement between $\Gamma=251\pm20$ s$^{-1}$ and the second moment is used as an argument for equal gradients. The argument is correct, but one needs to know that the decay is Gaussian, with the rate given by this second moment, and in section 10 we will give a more precise version of it, by using the decay itself.

Finally, let us discuss the limit $a\to\infty$. For 2 neighbors in krypton the biggest coefficient of an exchange is $\frac{25}{4}\cdot2b\simeq217$ s$^{-1}$, which is smaller than the typical gradient $a=1450$ s$^{-1}$, but not by much. For such a pair, with both gradients equal to this value, the program {\tt finite.py} computes the decay with all the exchanges, averages it over the directions of the field, and compares it with $g_2$. The difference is at most $0.002$ up to 10 ms, which is the region of interest for the enriched crystal, and at most $0.026$ up to 60 ms. So, the limit of big gradients is a good approximation.

\section{Second and fourth moments}

In the limit of big gradients the second moments are smaller than the number in Theorem \ref{samemoment}, and they can be obtained from the decay for pairs. When divided by the factor $\frac{297}{16}$ from Theorem \ref{vanvleck}, the numbers for krypton below are the factors $\frac{277}{297}$ and $\frac{1961}{1485}$ found in \cite{kol}, and used in \cite{cno}, \cite{ma1}. For more on such formulae, we refer to Freude and Haase \cite{fha}.

\begin{proposition}\label{second}
In the limit of big gradients, the second moment of the central line is $M_2=\mu_2f\sum_rD(r)^2$, with $\mu_2=\frac{4N^2-1}{12}$ without exchanges, and
$$\mu_2=\frac{4N^2-1}{12}-\frac{1}{4N}+\frac{(N^2+2)^2}{16N}$$
for different gradients, and with the extra term $\frac{(N^2-1)^2}{16N}$ for equal gradients. For krypton we obtain the numbers $\frac{33}{4}$, $\frac{277}{16}$ and $\frac{1961}{80}$.
\end{proposition}

\begin{proof}
The commutators $[H_{ij},C_i+C_j]$ for different pairs are orthogonal, so $M_2$ is the sum of the contributions of the pairs, which are $-g''(0)D(r)^2$. We have $\frac{1}{N}\big(\frac14+\frac94+\ldots+I^2\big)=\frac{4N^2-1}{12}$, which gives the first formula. For $g_1$ the frequency $\frac12$ is replaced by $\frac{N^2+2}{4}$, and for $g_2$ the product $\cos\frac{3s}{2}\cos ws$ contributes with $\frac94+w^2$, with $w=\frac{N^2-1}{4}$.
\end{proof}

With $\sum_rD(r)^2=\frac45\Sigma b^2$ in average, this gives for natural krypton $M_2=3330$, $6980$ and $9890$ s$^{-2}$. The fourth moment is more complicated, because it involves triples of spins. In \cite{cno} this was replaced by an estimate, based on the cubic lattice with 6 neighbors, but it can be computed exactly:

\begin{theorem}\label{fourth}
In the limit of big gradients, the fourth moment of the central line is
$$M_4=\mu_4f\sum_rD(r)^4+\frac{f^2}{2}\sum_{r\neq s}\Big[\alpha D(r)^2D(s)^2+\beta D(r)^2D(s)D(r-s)\Big]$$
with the constants being those in Table \ref{constants}, and with $r,s$ being nonzero.
\end{theorem}

\begin{proof}
Each coupling $H_{ij}$ is a sum of products $A_iB_j$ of operators of trace 0, and the commutators have trace 0 too, so $[H_{ij},C]$ is a sum of products of operators of trace 0, at both $i,j$. Let us take now the commutator with another coupling. If the 2 couplings have no common site, we obtain 0. If they have one common site, we obtain products of operators of trace 0 at 3 sites. And if they are the same, we obtain operators living at $i,j$, having trace 0 at one of these sites, or at both. Now since the products of operators of trace 0 at different sets of sites are orthogonal, in the square norm of $[H,[H,C]]$ we only have pairs and triples of sites, and for a triple, only the monomials of type $D_{12}^2D_{13}^2$ and $D_{12}^2D_{13}D_{23}$. By symmetry we have 2 constants, which can be found by computing the trace for 3 spins, in the cases $(D_{12},D_{13},D_{23})=(1,1,0)$ and $(1,1,1)$, where the matrices have size 1000. This is done by the program {\tt fourth.py}, which also checks the formula in another case. The pairs give $\mu_4=g''''(0)$. Finally, we have summed over the triples containing the origin, which leads to the above factors.
\end{proof}

\begin{table}[h]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
&$\mu_2$&$\mu_4$&$\alpha$&$\beta$&$f=0.1155$&$f=0.731$\\
\hline
no exchanges&$\frac{33}{4}$&$\frac{9669}{80}$&$\frac{3267}{8}$&$0$&$1.53$&$0.99$\\[2pt]
\hline
different gradients&$\frac{277}{16}$&$\frac{686129}{1280}$&$\frac{222757}{128}$&$\frac{3715}{64}$&$1.51$&$0.96$\\[2pt]
\hline
equal gradients&$\frac{1961}{80}$&$\frac{1142321}{1280}$&$\frac{13842941}{3200}$&$-\frac{1416133}{1600}$&$1.57$&$1.12$\\[2pt]
\hline
\end{tabular}
\medskip
\caption{\label{constants}The constants for the moments, and the ratio $M_4/3M_2^2$ with all the allowed exchanges, for a polycrystal, at the 2 concentrations used in the experiments.}
\end{table}

The lattice sums needed are, for a polycrystal and in units of $b$, as follows:
$$\sum_rD(r)^2\simeq11.563,\qquad\sum_rD(r)^4\simeq16.638,\qquad\sum_{r\neq s}D(r)^2D(s)^2\simeq118.72$$
Also, the sum of $D(r)^2D(s)D(r-s)$, which converges more slowly, is about $14.71$. We obtain in this way the last 2 columns of Table \ref{constants}. So, at $f=0.1155$ the ratio $M_4/3M_2^2$ is about $1.5$ in all cases, which is exactly the estimate from \cite{cno}. Since this ratio equals 1 for a Gaussian, the line looks like being close to a Gaussian, and this is the argument used in \cite{cno}, in order to exclude the dilution.

However, the moments of order 2 and 4 control the decay only at short times. To be more precise, we have here the following elementary fact:

\begin{theorem}
For any real decay $F$, with moments $M_2,M_4$, we have
$$1-\frac{M_2t^2}{2}\leq F(t)\leq1-\frac{M_2t^2}{2}+\frac{M_4t^4}{24}$$
and for natural krypton with equal gradients the $2$ bounds differ by less than $0.1$ only for $t\leq8.5$ {\rm ms}.
\end{theorem}

\begin{proof}
This follows from $1-\frac{x^2}{2}\leq\cos x\leq1-\frac{x^2}{2}+\frac{x^4}{24}$, by integrating with respect to the line. For natural krypton with equal gradients, $M_4=3\cdot1.57\,M_2^2$ with $M_2=9890$ s$^{-2}$, and solving $M_4t^4/24=0.1$ gives the value in the statement.
\end{proof}

Since the time found in the experiments is 17 ms, the moments of order 2 and 4 say very little about the shape of the decay, and a different method is needed.

\section{Products over the lattice}

At small concentration the spins interact mostly in pairs, and the decay can be computed at first order in $f$. The precise result, for a finite piece of crystal, is as follows:

\begin{proposition}\label{firstorder}
For a finite set of sites $\Lambda$, occupied with probability $f$, the decay is an analytic function of $f$ around $0$, and we have
$$F_\Lambda(t)=1+\frac{f}{|\Lambda|}\sum_{i\neq j}\big[g(D_{ij}t)-1\big]+O(f^2)$$
with $g$ being respectively $g_0,g_1,g_2$.
\end{proposition}

\begin{proof}
For a set of occupied sites $S$, let $N_S(t)=tr(e^{itH}Ce^{-itH}C^*)$. We have $N_\emptyset=0$, then $N_{\{i\}}=\kappa$, with $\kappa=tr(C_iC_i^*)$, and $N_{\{i,j\}}=2\kappa g(D_{ij}t)$. The average of $N_S(t)$ is a polynomial in $f$, and by expanding it we obtain:
$$\mathbb E(N_S(t))=|\Lambda|\kappa f+f^2\sum_{i<j}\big[2\kappa g(D_{ij}t)-2\kappa\big]+O(f^3)$$
At $t=0$ this is $|\Lambda|\kappa f$, exactly, and by dividing we obtain the result.
\end{proof}

When there are no exchanges we can do much better, because each of the other spins simply contributes with a phase. We obtain in this way the following formula, which for diluted spins $\frac12$ goes back to \cite{and}, see also \cite{dlk}:

\begin{theorem}
Without exchanges, the decay for a field in a given direction is
$$F(t)=\prod_{r\neq0}\Big[1-f+fg_0(D(r)t)\Big]$$
with the product being over the nonzero sites of the lattice, and converging absolutely.
\end{theorem}

\begin{proof}
The coherence at the origin gets multiplied by the product of the phases $e^{im_rD(r)t}$, over the occupied sites, with the levels $m_r$ being independent, and uniformly distributed. The average of each phase is $g_0(D(r)t)$, and by taking into account the occupation, we obtain the formula. As for the convergence, this is clear from $0\leq1-g_0(s)\leq Cs^2$, and from $\sum_rD(r)^2<\infty$.
\end{proof}

With exchanges there is no such formula, but Proposition \ref{firstorder} suggests using the same product, with $g_0$ being replaced by $g_1$ and $g_2$:

\begin{definition}
Associated to any decay $g$ for the pairs is the product
$$P(t)=\prod_{r\neq0}\Big[1-f+fg(D(r)t)\Big]$$
which we average over the direction of the field, in the case of a polycrystal.
\end{definition}

For $g=g_0$ this is the true decay. For $g=g_1,g_2$ this takes into account the exchanges between the origin and each of the other spins, but ignores the fact that an exchange can be perturbed by a third spin, or continue with a third spin. By construction, $P$ has the good second moment. Its fourth moment is given by the formula in Theorem \ref{fourth}, with $\alpha=6\mu_2^2$ and $\beta=0$, and for natural krypton the 2 fourth moments differ by less than $2\%$ for different gradients, and by less than $10\%$ for equal gradients.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$t$ (ms), $f=0.1155$&0&10&20&30&40&50&60\\
\hline
no exchanges&1&0.853&0.572&0.359&0.236&0.161&0.112\\
\hline
different gradients&1&0.727&0.373&0.195&0.108&0.065&0.039\\
\hline
equal gradients&1&0.641&0.266&0.121&0.060&0.034&0.018\\
\hline
\hline
$t$ (ms), $f=0.731$&0&2&4&6&8&10&12\\
\hline
no exchanges&1&0.959&0.845&0.684&0.508&0.347&0.217\\
\hline
different gradients&1&0.915&0.702&0.450&0.241&0.107&0.040\\
\hline
equal gradients&1&0.882&0.604&0.318&0.127&0.038&0.008\\
\hline
\end{tabular}
\medskip
\caption{\label{products}The product $P(t)$ for a polycrystal, at 2 concentrations.}
\end{table}

The products are computed by the program {\tt product.py}, with no random numbers involved, by using the sites up to distance 10, a Gaussian factor for the other ones, and a quadrature on the sphere. The results are given in Table \ref{products}, the precision being of about $10^{-5}$. In Figure \ref{logs} we have the same curves, at logarithmic scale, for natural krypton, and in Figure \ref{rich} we have those for the enriched crystal. The curves for natural krypton start as Gaussians, but after 10-15 ms they look very much like straight lines. This is the phenomenon that we want to understand.

\begin{figure}[h]
\begin{tikzpicture}[xscale=.17,yscale=2.5]
\draw[->] (0,-1.85)--(64,-1.85) node[below right]{\small$t$ (ms)};\draw[->] (0,-1.85)--(0,.2) node[right]{\small$P(t)$};
\foreach \x in {10,20,...,60}{\draw (\x,-1.87)--(\x,-1.83);\node[below] at (\x,-1.87){\small\x};}
\foreach \y/\t in {0/1,-.301/0.5,-.699/0.2,-1/0.1,-1.301/0.05,-1.699/0.02}{\draw (-.3,\y)--(.3,\y);\node[left] at (-.3,\y){\small\t};}
\draw[brown,very thick] plot[smooth] coordinates {(0,-0)(1.5,-0.002)(3,-0.006)(4.5,-0.015)(6,-0.026)(7.5,-0.04)(9,-0.056)(10.5,-0.076)(12,-0.098)(13.5,-0.122)(15,-0.147)(16.5,-0.175)(18,-0.203)(19.5,-0.233)(21,-0.263)(22.5,-0.294)(24,-0.324)(25.5,-0.355)(27,-0.386)(28.5,-0.416)(30,-0.445)(31.5,-0.474)(33,-0.502)(34.5,-0.53)(36,-0.557)(37.5,-0.583)(39,-0.609)(40.5,-0.635)(42,-0.66)(43.5,-0.685)(45,-0.71)(46.5,-0.735)(48,-0.76)(49.5,-0.784)(51,-0.809)(52.5,-0.833)(54,-0.857)(55.5,-0.881)(57,-0.904)(58.5,-0.927)(60,-0.95)};
\draw[blue,very thick] plot[smooth] coordinates {(0,-0)(1.5,-0.003)(3,-0.014)(4.5,-0.03)(6,-0.053)(7.5,-0.081)(9,-0.114)(10.5,-0.151)(12,-0.191)(13.5,-0.234)(15,-0.278)(16.5,-0.324)(18,-0.369)(19.5,-0.414)(21,-0.458)(22.5,-0.502)(24,-0.545)(25.5,-0.587)(27,-0.628)(28.5,-0.669)(30,-0.71)(31.5,-0.75)(33,-0.789)(34.5,-0.829)(36,-0.868)(37.5,-0.906)(39,-0.943)(40.5,-0.979)(42,-1.014)(43.5,-1.048)(45,-1.081)(46.5,-1.113)(48,-1.144)(49.5,-1.176)(51,-1.207)(52.5,-1.239)(54,-1.271)(55.5,-1.304)(57,-1.338)(58.5,-1.373)(60,-1.409)};
\draw[magenta,very thick] plot[smooth] coordinates {(0,-0)(1.5,-0.005)(3,-0.019)(4.5,-0.043)(6,-0.074)(7.5,-0.114)(9,-0.16)(10.5,-0.211)(12,-0.266)(13.5,-0.324)(15,-0.382)(16.5,-0.441)(18,-0.5)(19.5,-0.557)(21,-0.612)(22.5,-0.666)(24,-0.718)(25.5,-0.769)(27,-0.819)(28.5,-0.869)(30,-0.918)(31.5,-0.967)(33,-1.015)(34.5,-1.061)(36,-1.107)(37.5,-1.151)(39,-1.194)(40.5,-1.234)(42,-1.273)(43.5,-1.311)(45,-1.348)(46.5,-1.384)(48,-1.42)(49.5,-1.457)(51,-1.494)(52.5,-1.533)(54,-1.573)(55.5,-1.614)(57,-1.657)(58.5,-1.701)(60,-1.746)};
\node[brown,right] at (60.3,-.95){\small no exchanges};\node[blue,right] at (60.3,-1.41){\small different};\node[magenta,right] at (60.3,-1.71){\small equal};
\end{tikzpicture}
\caption{\label{logs}The products for natural krypton, at logarithmic scale.}
\end{figure}

\begin{figure}[h]
\begin{tikzpicture}[xscale=.72,yscale=3.1]
\draw[->] (0,0)--(15.8,0) node[right]{\small$t$ (ms)};\draw[->] (0,-.15)--(0,1.13) node[right]{\small$F(t)$};
\foreach \x in {5,10,15}{\draw (\x,-.02)--(\x,.02);\node[below] at (\x,-.06){\small\x};}
\foreach \y in {.5,1}{\draw (-.08,\y)--(.08,\y);\node[left] at (-.08,\y){\small$\y$};}
\draw[blue,dashed] plot[smooth] coordinates {(0,1)(0.5,0.994)(1,0.978)(1.5,0.951)(2,0.915)(2.5,0.871)(3,0.819)(3.5,0.763)(4,0.702)(4.5,0.639)(5,0.575)(5.5,0.511)(6,0.45)(6.5,0.391)(7,0.337)(7.5,0.286)(8,0.241)(8.5,0.2)(9,0.164)(9.5,0.134)(10,0.107)(10.5,0.085)(11,0.067)(11.5,0.052)(12,0.04)(12.5,0.03)(13,0.023)(13.5,0.017)(14,0.012)(14.5,0.009)(15,0.006)};
\draw[magenta,dashed] plot[smooth] coordinates {(0,1)(0.5,0.992)(1,0.969)(1.5,0.932)(2,0.882)(2.5,0.822)(3,0.754)(3.5,0.68)(4,0.604)(4.5,0.528)(5,0.453)(5.5,0.383)(6,0.318)(6.5,0.26)(7,0.208)(7.5,0.164)(8,0.127)(8.5,0.096)(9,0.072)(9.5,0.052)(10,0.038)(10.5,0.026)(11,0.018)(11.5,0.012)(12,0.008)(12.5,0.005)(13,0.003)(13.5,0.002)(14,0.001)(14.5,0.001)(15,0)};
\draw[blue,very thick] plot[smooth] coordinates {(0.00,1.000)(1.25,0.966)(2.50,0.871)(3.75,0.732)(5.00,0.571)(6.25,0.409)(7.50,0.264)(8.75,0.147)(10.00,0.062)(11.25,0.007)(12.50,-0.023)(13.75,-0.035)(15.00,-0.034)};
\draw[magenta,very thick] plot[smooth] coordinates {(0.00,1.000)(1.25,0.952)(2.50,0.823)(3.75,0.645)(5.00,0.457)(6.25,0.290)(7.50,0.161)(8.75,0.071)(10.00,0.017)(11.25,-0.011)(12.50,-0.022)(13.75,-0.022)(15.00,-0.017)};
\node[blue,right] at (6.3,.52){\small different gradients};\node[magenta,left] at (4.3,.47){\small equal gradients};
\end{tikzpicture}
\caption{\label{rich}The decay in krypton enriched to $73.1\%$. The dashed curves are the products $P$, and the other ones contain the exchanges, with clusters of 8 spins for equal gradients, and of 6 spins for different ones.}
\end{figure}

\section{The exponential law}

We prove here that the products over the lattice do decay exponentially, at any fixed concentration. The idea is that at time $t$ the coupling $D(r)t$ is of order 1 at distance $|r|\sim t^{1/3}$, so that the number of sites which matter is proportional to $t$, and each of these sites contributes to $P$ with a factor.

\begin{theorem}\label{explaw}
Let $g(s)=\sum_kp_k\cos(\nu_ks)$ with $p_k>0$, $\sum_kp_k=1$, and assume that $f<\frac12$, or more generally that $1-f+fg$ is bounded below by a positive constant. Then, for any direction of the field,
$$\lim_{t\to\infty}\frac{-\log P(t)}{t}=K(f),\qquad K(f)=\frac{16\sqrt2\,\pi}{9\sqrt3}\,b\int_0^\infty\frac{-\log(1-f+fg(s))}{s^2}\,ds$$
and the same holds for the product for a polycrystal.
\end{theorem}

\begin{proof}
We set $\varphi(s)=-\log(1-f+fg(s))$. This function is continuous and even, and satisfies $0\leq\varphi(s)\leq C\min(s^2,1)$. By rescaling the lattice $L$, we have:
$$\frac{-\log P(t)}{t}=\frac{1}{t}\sum_{r\in L-\{0\}}\varphi(D(r)t)=\frac{1}{t}\sum_{y\in t^{-1/3}L-\{0\}}\varphi(D(y))$$

The function $y\to\varphi(D(y))$ is bounded, continuous outside the origin, and dominated by $C|y|^{-6}$. The lattice $t^{-1/3}L$ has $\sqrt2\,t$ points per unit volume, so what we have is a Riemann sum. The points with $|y|<\varepsilon$ contribute with at most $C\varepsilon^3$, and outside this ball the convergence of the Riemann sums is clear. Thus the limit exists, and is given by:
$$K(f)=\sqrt2\int_{\mathbb R^3}\varphi(D(y))\,dy$$

In order to compute this integral we use polar coordinates, $y=\rho\omega$. With $D(y)=bk/\rho^3$, where $k=1-3\cos^2\theta$, the change of variables $s=b|k|/\rho^3$ gives:
$$\int_0^\infty\varphi\left(\frac{bk}{\rho^3}\right)\rho^2d\rho=\frac{b|k|}{3}\int_0^\infty\frac{\varphi(s)}{s^2}\,ds$$

Since the integral of $|1-3x^2|$ on $[0,1]$ is $\frac{4}{3\sqrt3}$, the integral of $|k|$ over the sphere is $4\pi\cdot\frac{4}{3\sqrt3}$, and we obtain $K(f)=\sqrt2\cdot\frac{16\pi}{3\sqrt3}\cdot\frac{b}{3}\int_0^\infty\frac{\varphi(s)}{s^2}ds$, as claimed. Finally, the convergence is uniform with respect to the direction of the field, by rotating the lattice and using the same estimates, and this gives the last assertion.
\end{proof}

There are several comments to be made, about this result. First, the structure of the lattice has disappeared, and only the density of the sites is left. Also, if we modify the coupling for finitely many sites, for instance because of an indirect coupling between neighbors, of the type discussed for xenon in \cite{cob}, this does not change the limit, when $f<\frac12$. Thus, the exponential law is quite robust.

Regarding now the concentrations allowed, the minimum of $g$ is $-1$ for $g_0$, attained at $s=2\pi$, and about $-0.887$ for $g_1$, and $-0.854$ for $g_2$. Thus, the result holds up to the concentrations $0.5$ for $g_0$, and $0.530$ for $g_1$, and $0.539$ for $g_2$. Natural krypton is well below these values, and the enriched crystal is above them. Beyond these values some of the factors of the product vanish, or change sign, and for a given direction of the field there is no limit, as we will see in section 10. However, for a polycrystal the exponential law survives:

\begin{theorem}\label{powder}
Let $g$ be one of the functions $g_0,g_1,g_2$, and let $0<f\leq1$. For a polycrystal,
$$\lim_{t\to\infty}\frac{-\log P(t)}{t}=K(f),\qquad K(f)=\frac{16\sqrt2\,\pi}{9\sqrt3}\,b\int_0^\infty\frac{-\log|1-f+fg(s)|}{s^2}\,ds$$
with the integral being convergent, even when the function $1-f+fg$ has zeros.
\end{theorem}

\begin{proof}
The function $h=1-f+fg$ is analytic, periodic, not constant, and takes values in $[-1,1]$. Thus $\varphi=-\log|h|$ is positive, equals $O(s^2)$ at 0, and has finitely many singularities in a period, all logarithmic, so that it belongs to $L^p$ on a period, for any $p<\infty$. In particular the integral converges. Let $P_u$ be the product for a field in the direction of $u$. The sites $r,-r$ have the same factor, and so $P_u\geq0$. Also, for a given $t$ only finitely many factors can vanish, for $u$ in a set of measure 0, so that $P(t)$, which is the average of $P_u(t)$ over the sphere, is strictly positive.

For the first estimate, let $\varphi_M=\min(\varphi,M)$. This function is continuous and bounded, and is $O(s^2)$ at 0, so the proof of Theorem \ref{explaw} applies to it, uniformly in $u$. We conclude that the lower limit of $-\frac1t\log P(t)$ is bigger than $K_M$, the number obtained from $K(f)$ by replacing $\varphi$ by $\varphi_M$. With $M\to\infty$ we have $K_M\to K(f)$, by monotone convergence.

For the second estimate, we use the fact that $-\log$ is convex, which gives:
$$-\log P(t)\leq\int_{S^2}-\log P_u(t)\,du=\sum_{r\neq0}H\left(\frac{bt}{|r|^3}\right),\qquad H(a)=\int_0^1\varphi\big(a(1-3x^2)\big)dx$$
The law of $z=1-3x^2$ has density $\frac{1}{2\sqrt3\sqrt{1-z}}$ on $[-2,1]$, which belongs to $L^{3/2}$. On the other hand, the functions $z\to\varphi(az)$ are bounded in $L^3[-2,1]$ for $a\geq\delta$, for any $\delta>0$, and depend continuously on $a$, as we can see by approximating $\varphi$ by continuous periodic functions. Thus $H$ is continuous and bounded, and we have as well $H(a)=O(a^2)$ at 0. So, as before, the above sum divided by $t$ is a Riemann sum, which converges to $\sqrt2\int_{\mathbb R^3}H(b|y|^{-3})dy$. By using polar coordinates, as in the proof of Theorem \ref{explaw}, this integral equals $K(f)$, and this gives the result.
\end{proof}

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
&no exchanges&different gradients&equal gradients\\
\hline
$f=0.1155$&$37.5$&$56.4$&$70.2$\\
\hline
$f=0.731$&$352.9$&$604.5$&$798.0$\\
\hline
\end{tabular}
\medskip
\caption{\label{powders}The rates $K(f)$ for the 2 krypton crystals, in s$^{-1}$.}
\end{table}

In order to compute $K(f)$ we can use the formula $\sum_{k\in\mathbb Z}\frac{1}{(s+kL)^2}=\frac{\pi^2}{L^2\sin^2(\pi s/L)}$, with $L=8\pi$ being the period of $g$, which leads to an integral over a period. The results, obtained with the program {\tt powder.py}, are given in Table \ref{powders}. For natural krypton with equal gradients, $-\frac1t\log P(t)$ equals $66.2,70.3,67.0,67.7$ s$^{-1}$ at $20,40,60,80$ ms, and so we are close to the limit, in the region which was measured. For the enriched crystal, this quantity is $596$ s$^{-1}$ at $20$ ms, where $P$ is already of order $10^{-5}$, and $630$ s$^{-1}$ at $60$ ms. So, in that case the exponential law is true, but cannot be seen, and what matters is the beginning of the decay.

\begin{figure}[h]
\begin{tikzpicture}[xscale=17,yscale=.105]
\draw[->] (0,10)--(.6,10) node[right]{\small$f$};\draw[->] (0,10)--(0,51) node[right]{\small$K(f)/fb$};
\foreach \x in {.1,.2,.3,.4,.5}{\draw (\x,9.5)--(\x,10.5);\node[below] at (\x,9.5){\small$\x$};}
\foreach \y in {20,30,40}{\draw (-.004,\y)--(.004,\y);\node[left] at (-.004,\y){\small\y};}
\draw[dashed,gray] (.1155,10)--(.1155,48) node[right]{\small natural krypton};
\draw[brown,very thick] plot coordinates {(0.002,17.92)(0.044,18.19)(0.087,18.47)(0.129,18.77)(0.172,19.09)(0.214,19.43)(0.257,19.8)(0.299,20.2)(0.342,20.64)(0.384,21.12)(0.427,21.65)(0.469,22.28)(0.484,22.53)(0.494,22.74)(0.499,22.88)};
\draw[blue,very thick] plot coordinates {(0.002,26.88)(0.047,27.34)(0.092,27.83)(0.138,28.36)(0.183,28.93)(0.228,29.55)(0.273,30.22)(0.318,30.96)(0.363,31.78)(0.409,32.7)(0.454,33.75)(0.499,34.97)(0.514,35.43)(0.524,35.77)(0.529,35.97)};
\draw[magenta,very thick] plot coordinates {(0.002,33.34)(0.048,33.97)(0.094,34.66)(0.14,35.4)(0.186,36.21)(0.232,37.09)(0.278,38.08)(0.324,39.17)(0.37,40.42)(0.416,41.85)(0.462,43.53)(0.508,45.58)(0.523,46.37)(0.533,46.95)(0.538,47.26)};
\node[brown,right] at (.5,22.5){\small no exchanges};\node[blue,right] at (.53,35){\small different};\node[magenta,right] at (.54,46.5){\small equal};
\end{tikzpicture}
\caption{\label{rates}The rate $K(f)$, divided by $fb$, as function of the concentration, up to the first zero of $1-f+fg$.}
\end{figure}

At small concentration the rate becomes proportional to $f$, and the integral can be computed:

\begin{theorem}\label{dilute}
We have $K(f)\geq K'(0)f$, and $K(f)\sim K'(0)f$ when $f\to0$, where
$$K'(0)=\frac{8\sqrt2\,\pi^2}{9\sqrt3}\,\nu(g)\,b$$
with $\nu(g)$ being the mean of the frequencies. On any lattice, with $n$ spins $N-\frac12$ per unit volume, with equal gradients and $N\geq3$, or with different gradients, we obtain the rates
$$\frac{8\pi^2}{9\sqrt3}\left(N-\frac{7}{4N}\right)n\cdot\frac{\mu_0\hbar\gamma^2}{4\pi},\qquad\frac{2\pi^2}{3\sqrt3}\,Nn\cdot\frac{\mu_0\hbar\gamma^2}{4\pi}$$
and in the second case, without the exchanges we have an extra factor $\frac23$.
\end{theorem}

\begin{proof}
We have $-\log(1-x)\geq x$, which gives $K(f)\geq K'(0)f$, and by dominated convergence we obtain as well the equivalent for $f\to0$, with $K'(0)$ being given by the formula in Theorem \ref{explaw}, with $1-g(s)$ instead of the logarithm. Now with $\int_0^\infty\frac{1-\cos(\nu s)}{s^2}ds=\frac{\pi|\nu|}{2}$ we obtain the formula in the statement. For the second assertion, $\sqrt2f/d^3$ is the density $n$, and $bd^3=\frac{\mu_0\hbar\gamma^2}{4\pi}$, and we can use Theorem \ref{frequencies}. Finally, for other lattices the proof of Theorem \ref{explaw} is the same, with $\sqrt2$ replaced by the number of sites per unit volume.
\end{proof}

For $I=\frac12$, where there are no gradients, we are in the second case, with $N=1$, and the constant is $\frac{2\pi^2}{3\sqrt3}\simeq3.80$, which is the value found in the theory of diluted magnets, see \cite{and}, \cite{kab} and the book of Abragam \cite{abr}. For bigger spins with different gradients we obtain the same formula, multiplied by $N$.

In the case of krypton we have $K'(0)\simeq33.31\,b$ for equal gradients, and $K'(0)\simeq26.86\,b$ for different gradients. In Table \ref{times} we give the corresponding times, and those coming from the function $K(f)$, computed by the program {\tt rate.py}. We have added 2 germanium crystals, of concentrations $7.76\%$ and $1\%$, the nucleus of germanium-73 having spin $\frac92$ too, without taking into account the indirect couplings between its neighbors.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
&no exchanges&different&equal\\
\hline
krypton, $1/(K'(0)f)$&27.8&18.5&14.9\\
\hline
krypton, $1/K(f)$&26.7&17.7&14.2\\
\hline
germanium $7.76\%$, $1/(K'(0)f)$&24.9&16.6&13.4\\
\hline
germanium $1\%$, $1/(K'(0)f)$&193&129&104\\
\hline
\end{tabular}
\medskip
\caption{\label{times}The limiting times $T$, in ms, for natural krypton, and for 2 germanium crystals.}
\end{table}

These germanium crystals were studied in \cite{pss}, and their echoes are sums of 2 exponentials, the slow one having times $15.8$ ms and $17$ ms for the first crystal, for a field in the directions $[111]$ and $[110]$, and $185$ ms and $127$ ms for the second one. Thus, the theoretical values for different gradients, $16.6$ ms and $129$ ms, agree with 3 of these 4 measurements. The remaining one, $185$ ms, shows a dependence on the direction of the field which is not in our formula, and which remains to be understood.

Regarding now the other values of $f$, the function $K$ has a power series, whose coefficients can be computed exactly. The result here is as follows:

\begin{proposition}\label{series}
For $f<\frac12$ we have the formula
$$K(f)=\frac{8\sqrt2\,\pi^2}{9\sqrt3}\,b\sum_{k=1}^\infty\frac{c_k}{k}f^k,\qquad c_k=\frac{2}{\pi}\int_0^\infty\frac{(1-g(s))^k}{s^2}\,ds$$
and when the numbers $\nu_k,p_k$ are rational, the numbers $c_k$ are positive rationals. We have $c_1=\nu(g)$, and $c_2=\sum_{kl}p_kp_l\min(|\nu_k|,|\nu_l|)$.
\end{proposition}

\begin{proof}
The series is obtained by expanding the logarithm, which is allowed because $0\leq f(1-g)\leq2f<1$. The function $(1-g)^k$ is a finite sum $\sum_jq_j\cos(\omega_js)$ vanishing at 0, so that $\sum_jq_j=0$, and by using $\int_0^\infty\frac{1-\cos(\omega s)}{s^2}ds=\frac{\pi|\omega|}{2}$ we obtain $c_k=-\sum_jq_j|\omega_j|$, which is rational. For $k=2$ we have $(1-g)^2=2(1-g)-(1-g^2)$, and the frequencies of $g^2$ are $|\nu_k\pm\nu_l|$, whose mean is $\max(|\nu_k|,|\nu_l|)$. Thus $c_2=2\nu(g)-\sum_{kl}p_kp_l\max(|\nu_k|,|\nu_l|)$, which gives the formula in the statement.
\end{proof}

For krypton the first numbers $c_k$ are $\frac{93}{20},\frac{371}{100},\frac{4239}{1000}$ for equal gradients, and $\frac{15}{4},\frac{11}{4},\frac{2871}{1000}$ for different gradients. At $f=0.1155$ this gives rates which are $5.1\%$ and $4.6\%$ above the first order, in agreement with Table \ref{times}.

Finally, let us discuss the gradients which change slowly in space, as in section 4. We assume that we have $a_i=a+\delta_i$ with $a\to\infty$, and with $\delta_i=G\langle r_i,v\rangle$, where $v$ is a unit vector, and $G$ is the slope. By using the decay for pairs from Theorem \ref{slowpair} we can form the product over the lattice, as before, and the result is as follows:

\begin{theorem}\label{slope}
For $f<\frac12$, for any given direction of the field, and for any slope $G\neq0$, no matter how small, the product over the lattice has an exponential rate, which is the rate for different gradients.
\end{theorem}

\begin{proof}
Let $g_{r}(t)$ be the decay for the pair $(0,r)$. By Theorem \ref{slowpair} its second moment does not depend on $G$, and so $0\leq1-g_{r}(t)\leq C\min(D(r)^2t^2,1)$, with $C$ not depending on $G$. Thus we can argue as in the proof of Theorem \ref{explaw}. With $r=t^{1/3}y$ we have $D(r)t=D(y)$, and the difference between the 2 gradients is $x=Gt^{1/3}\langle y,v\rangle$. When $\langle y,v\rangle\neq0$ this goes to infinity with $t$, and we have:
$$(\Omega-|x|)t\simeq\frac{w^2D(r)^2t}{2|x|}=\frac{w^2D(y)^2}{2|G\langle y,v\rangle|\,t^{4/3}}\to0$$
Thus $c(t)\to1$, and the decay for the pair converges to $g_1(D(y))$, uniformly when $y$ stays in a compact set avoiding the origin, and a small neighborhood of the plane orthogonal to $v$. By the above estimate, the sites outside such a set contribute to the limit with an arbitrarily small quantity, and we obtain the same limit as in Theorem \ref{explaw}, with $g=g_1$.
\end{proof}

So, at very long times all crystals with a slope behave as if the gradients were different. At the times of the experiments things depend on the size of $G$, and we will see numerical results in section 10.

\section{The shape of the line}

We have seen that the moments of order 2 and 4 of the line are those of something close to a Gaussian, while the decay is almost exponential. We explain here this phenomenon. The product $P(t)$, for a given direction of the field, is the Fourier transform of a probability measure, which is the line, and we have the following description of it:

\begin{proposition}\label{series2}
The line is the law of the random variable
$$X=\sum_{r\neq0}\varepsilon_r\xi_rD(r)$$
with $\varepsilon_r\in\{0,1\}$ being equal to $1$ with probability $f$, and with $\xi_r$ being equal to each $\pm\nu_k$ with probability $\frac{p_k}{2}$, all these variables being independent.
\end{proposition}

\begin{proof}
The Fourier transform of the law of $\varepsilon_r\xi_rD(r)$ is $1-f+f\sum_kp_k\cos(\nu_kD(r)t)$, which is the factor of $P(t)$ corresponding to $r$. The variables being centered, and the sum of the variances being finite, the series converges, and its law has Fourier transform $P$.
\end{proof}

When $f$ is small the sum is dominated by its biggest term, and this is where the exponential decay comes from. To be more precise, we have the following result:

\begin{theorem}\label{shape}
Assume $f<\frac12$, or more generally that $1-f+fg$ is bounded below by a positive constant. Then the line has the following properties:
\begin{enumerate}
\item Its density is the restriction of an analytic function in the strip $|{\rm Im}\,z|<K(f)$.

\item Its tails are at most Gaussian, $\mathbb P(|X|\geq x)\leq2e^{-x^2/2\sigma^2}$.
\end{enumerate}
Here $\sigma$ is given by $\sigma^2=\max_k\nu_k^2\sum_rD(r)^2$.
\end{theorem}

\begin{proof}
The density is $\rho(x)=\frac{1}{2\pi}\int P(t)e^{-ixt}dt$. By Theorem \ref{explaw}, for any $\varepsilon>0$ we have $P(t)=O(e^{-(K(f)-\varepsilon)|t|})$, and so the integral converges for $|{\rm Im}\,x|<K(f)$, and defines an analytic function there. Regarding the tails, with $\nu=\max_k|\nu_k|$ and by using $\cosh x\leq e^{x^2/2}$ we have, for any $\lambda\in\mathbb R$:
$$\mathbb E(e^{\lambda X})=\prod_r\left[1-f+f\sum_kp_k\cosh(\lambda\nu_kD(r))\right]\leq\prod_re^{\lambda^2\nu^2D(r)^2/2}=e^{\lambda^2\sigma^2/2}$$
Thus $\mathbb P(X\geq x)\leq e^{\lambda^2\sigma^2/2-\lambda x}$, and with $\lambda=\frac{x}{\sigma^2}$ we obtain the result.
\end{proof}

A Lorentzian of half-width $K$ is analytic in the strip $|{\rm Im}\,z|<K$, and no more, having poles at $\pm iK$. This suggests comparing the center of our line with a Lorentzian of half-width $K(f)$. For natural krypton, as a polycrystal and with equal gradients, we have computed the line with the program {\tt line.py}, and the result is in Figure \ref{line}. Up to $200$ s$^{-1}$, which is almost 3 times $K(f)$, the line agrees with the Lorentzian having the same value at 0, up to $18\%$. This is only an approximation, because 2 analytic functions which are equal on an interval are equal everywhere, and the half-width of the line is $75$ s$^{-1}$, instead of $K(f)=70$ s$^{-1}$. The tails beyond $200$ s$^{-1}$ contain only $5.8\%$ of the line, but they give $39\%$ of the second moment, and $74\%$ of the fourth moment.

\begin{figure}[h]
\begin{tikzpicture}[xscale=2.1,yscale=1.15]
\draw[->] (0,-3.3)--(5.9,-3.3) node[below]{\small$x$ (s$^{-1}$)};\draw[->] (0,-3.3)--(0,1.1) node[right]{\small density};
\foreach \x in {1,...,5}{\draw (\x,-3.35)--(\x,-3.25);\node[below] at (\x,-3.35){\small\x00};}
\foreach \y/\t in {0/1,-1/10^{-1},-2/10^{-2},-3/10^{-3}}{\draw (-.03,\y)--(.03,\y);\node[left] at (-.03,\y){\small$\t$};}
\draw[brown,thick,dashed] plot[smooth] coordinates {(0.0,0.722)(0.2,0.688)(0.4,0.600)(0.6,0.484)(0.8,0.361)(1.0,0.241)(1.2,0.129)(1.4,0.026)(1.6,-0.069)(1.8,-0.157)(2.0,-0.237)(2.2,-0.312)(2.4,-0.381)(2.6,-0.445)(2.8,-0.505)(3.0,-0.562)(3.2,-0.615)(3.4,-0.666)(3.6,-0.713)(3.8,-0.759)(4.0,-0.802)(4.2,-0.843)(4.4,-0.882)(4.6,-0.920)(4.8,-0.956)(5.0,-0.991)(5.2,-1.024)(5.4,-1.057)(5.6,-1.088)};
\draw[blue,thick,dashed] plot[smooth] coordinates {(0.0,0.603)(0.2,0.595)(0.4,0.568)(0.6,0.524)(0.8,0.463)(1.0,0.384)(1.2,0.287)(1.4,0.173)(1.6,0.041)(1.8,-0.108)(2.0,-0.275)(2.2,-0.459)(2.4,-0.661)(2.6,-0.881)(2.8,-1.118)(3.0,-1.373)(3.2,-1.645)(3.4,-1.935)(3.6,-2.243)(3.8,-2.568)(4.0,-2.910)};
\draw[magenta,very thick] plot[smooth] coordinates {(0.0,0.722)(0.2,0.690)(0.4,0.608)(0.6,0.504)(0.8,0.395)(1.0,0.286)(1.2,0.173)(1.4,0.055)(1.6,-0.070)(1.8,-0.196)(2.0,-0.321)(2.2,-0.446)(2.4,-0.578)(2.6,-0.721)(2.8,-0.877)(3.0,-1.044)(3.2,-1.218)(3.4,-1.396)(3.6,-1.577)(3.8,-1.760)(4.0,-1.944)(4.2,-2.131)(4.4,-2.315)(4.6,-2.502)(4.8,-2.684)(5.0,-2.879)(5.2,-3.069)};
\node[brown,right] at (3.5,-.45){\small Lorentzian of half-width $K(f)$};\node[blue,left] at (3.35,-2.2){\small Gaussian};\node[magenta,right] at (4,-1.75){\small the line};
\end{tikzpicture}
\caption{\label{line}The central line of natural krypton, for the product $P$ and equal gradients, at logarithmic scale, in units of $10^{-3}$ s. The Lorentzian has the same value at 0, and the Gaussian has the same second moment.}
\end{figure}

Regarding the tails, these are in fact much smaller than those of a Gaussian. The reason is that, in order to have $X>x$, the variables $\xi_r$ must have the correct sign for a number of sites which is exponential in $x$. The precise result is as follows:

\begin{theorem}\label{tails}
For any concentration $f>0$, and for a given direction of the field, we have
$$\lim_{x\to\infty}\frac{1}{x}\,\log\log\frac{1}{\mathbb P(X>x)}=\frac{1}{B},\qquad B=\frac{16\sqrt2\,\pi}{9\sqrt3}\,b\max_k|\nu_k|$$
and for krypton with equal gradients, or with different gradients, $B\simeq535$ ${\rm s}^{-1}$.
\end{theorem}

\begin{proof}
We arrange the nonzero numbers $|D(r)|$ in decreasing order, $d_1\geq d_2\geq\ldots$ By the same computation as in the proof of Theorem \ref{explaw}, the number of sites with $|D(r)|>y$ is equivalent to $\frac{A_0}{y}$ when $y\to0$, with $A_0=\frac{16\sqrt2\,\pi}{9\sqrt3}b$, and so $d_n\simeq\frac{A_0}{n}$. We set $\nu=\max_k|\nu_k|$, so that $B=A_0\nu$.

For the upper bound, the logarithm of $\mathbb E(e^{\lambda X})$ is at most $\sum_n\min(\lambda\nu d_n,\frac12\lambda^2\nu^2d_n^2)$. The terms with $n\leq\lambda$ contribute with at most $(B+o(1))\lambda\log\lambda$, and the other ones with $O(\lambda)$. Thus $\log\mathbb P(X>x)\leq(B+o(1))\lambda\log\lambda-\lambda x$, and with $\lambda=e^{x/(B+\varepsilon)}$ this is smaller than $-cxe^{x/(B+\varepsilon)}$, with $c>0$.

For the lower bound, let $n$ be the integer part of $e^{x/(B-\varepsilon)}$, and ask for the first $n$ variables $\varepsilon_r\xi_rD(r)$ to take their maximal values $\nu d_1,\ldots,\nu d_n$, and for the remaining ones to have sum $\geq0$. This happens with probability at least $\frac12q^n$, with $q>0$ fixed, and the sum is then at least $(B+o(1))\log n$, which is bigger than $x$, for $x$ big. Thus $\log\frac{1}{\mathbb P(X>x)}\leq Cn$, and with $\varepsilon\to0$ we obtain the result.
\end{proof}

Let us look as well at the limit of small concentrations, where the center becomes a Lorentzian. Here the moments say nothing about its shape:

\begin{theorem}\label{smallf}
When $f\to0$, the variable $X/f$ converges in law to the Lorentzian of half-width $K'(0)$. However, the moments of the line, for a given direction of the field, satisfy
$$\frac{M_4}{3M_2^2}=1-\frac{\sum_rD(r)^4}{\big(\sum_rD(r)^2\big)^2}+\frac{1}{f}\cdot\frac{\mu_4\sum_rD(r)^4}{3\mu_2^2\big(\sum_rD(r)^2\big)^2}$$
with $\mu_2,\mu_4$ being the second and fourth moments of $\xi_r$.
\end{theorem}

\begin{proof}
We must prove that $P(t/f)\to e^{-K'(0)|t|}$. With $T=t/f$ we have
$$-\log P(T)=f\sum_r\big[1-g(D(r)T)\big]+O(f^2T)$$
because $0\leq1-g(s)\leq C\min(s^2,1)$ gives $\sum_r(1-g(D(r)T))^2=O(T)$. The error is $O(ft)$, and goes to 0. As in the proof of Theorem \ref{explaw}, the sum is equivalent to $T$ times the integral there, with $1-g$ instead of $\varphi$, and by Theorem \ref{dilute} we obtain $fT\cdot K'(0)=K'(0)t$. As for the moments, for a sum of independent centered variables $X_r$ we have $M_4=\sum_r\mathbb E(X_r^4)+3\sum_{r\neq s}\mathbb E(X_r^2)\mathbb E(X_s^2)$, and with $\mathbb E(X_r^2)=f\mu_2D(r)^2$ and $\mathbb E(X_r^4)=f\mu_4D(r)^4$ we obtain the formula in the statement.
\end{proof}

For a polycrystal the moments must be averaged before taking the quotient. With equal gradients the coefficient of $\frac1f$ is then about $0.062$, and the ratio at $f=0.1155$ is $1.42$, to be compared with the value $1.57$ from Table \ref{constants}, which takes into account the triples of spins. Thus the ratio $M_4/3M_2^2$ equals 100, which is the value required in \cite{cno}, only for $f\simeq0.0006$, that is, about 190 times less than in natural krypton. On the other hand, as shown in Figure \ref{line}, at $f=0.1155$ the center of the line is already close to a Lorentzian. So, the criterion in \cite{cno}, which comes from a mixture of a Gaussian with a Lorentzian which is cut very far, is not adapted here, the Lorentzian being cut at a few times its width.

\section{Exchanges in small clusters}

We have seen that the product $P$ is exact at first order in $f$, and has the good second moment. It remains to see what happens with the exchanges involving 3 or more spins. This is a quantum problem with many bodies, which we solve numerically, by using the fact that the active spins are diluted. Such expansions in clusters are commonly used for the spins of electrons in a bath of nuclei, see Yang and Liu \cite{yli}. For diluted spins $\frac12$, a method combining moments and diagonalization can be found in the work of Drabold and Fedders \cite{dfe}. In our case things are simpler, because of Theorem \ref{blocks}, and the method is as follows:
\begin{enumerate}
\item We choose a random direction for the field, and a random crystal around the origin, up to distance $6.3$, with random levels, and with one active spin at the origin.

\item We keep the $n-1$ active spins having the strongest couplings with the origin, and we solve exactly the system of $n$ spins, by using the blocks in Theorem \ref{blocks}, and by computing the coherence which goes from the origin to all the $n$ sites.

\item The other spins are treated as in the product $P$, and their static fields act on all the spins of the cluster, for the levels $|m|\geq\frac32$.
\end{enumerate}

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$f=0.1155$, $t$ (ms)&10&20&30&40&50&60\\
\hline
equal, $n=2$&$0.003$&$0.010$&$0.012$&$0.009$&$0.006$&$0.005$\\
\hline
equal, $n=3$&$0.003$&$0.004$&$0.006$&$0.004$&$0.003$&$0.004$\\
\hline
equal, $n=4$&$0.004$&$0.003$&$0.007$&$0.006$&$0.006$&$0.005$\\
\hline
equal, $n=5$&$0.005$&$0.005$&$0.009$&$0.007$&$0.006$&$0.004$\\
\hline
equal, $n=8$&$0.006$&$0.010$&$0.014$&$0.011$&$0.009$&$0.007$\\
\hline
different, $n=5$&$-0.001$&$-0.013$&$-0.002$&$0.001$&$-0.001$&$-0.002$\\
\hline
\hline
$f=0.731$, $t$ (ms)&2.5&5&7.5&10&12.5&15\\
\hline
equal, $n=3$&$0.001$&$0.003$&$0.002$&$-0.005$&$-0.008$&$-0.004$\\
\hline
equal, $n=4$&$0.001$&$0.004$&$0.001$&$-0.008$&$-0.011$&$-0.007$\\
\hline
equal, $n=5$&$0.001$&$0.004$&$-0.001$&$-0.012$&$-0.016$&$-0.010$\\
\hline
equal, $n=6$&$0.000$&$0.003$&$-0.002$&$-0.016$&$-0.020$&$-0.013$\\
\hline
equal, $n=7$&$0.001$&$0.004$&$-0.003$&$-0.018$&$-0.024$&$-0.016$\\
\hline
equal, $n=8$&$0.001$&$0.004$&$-0.003$&$-0.021$&$-0.027$&$-0.018$\\
\hline
different, $n=6$&$0.001$&$-0.004$&$-0.022$&$-0.045$&$-0.054$&$-0.040$\\
\hline
\end{tabular}
\medskip
\caption{\label{clusters}The change of the decay, with respect to the product $P$, when solving exactly clusters of $n$ spins. The statistical errors are at most $0.002$, except for the last row, where they are at most $0.005$.}
\end{table}

Thus, what we have outside the cluster is still an approximation. For $n=1$ this procedure gives back $P$. The results, obtained with the program {\tt clusters.py}, and with the program {\tt increments.py} for the bigger clusters, which only uses the arrangements that can be reached from the initial one, are given in Table \ref{clusters}. We have used between $12000$ and $100000$ random crystals, and the differences are computed for the same crystals, so as to have small statistical errors.

The conclusion is that for natural krypton the exchanges beyond the product change the decay by about $0.01$, in both cases, and that from $n=5$ on, each new spin in the clusters changes this by at most $0.002$. For the enriched crystal the changes are small too, in the region where the decay is bigger than $0.05$. At longer times the corrections still grow with $n$, by $0.004,0.004,0.003$ for the last 3 spins, and the values there are less reliable. However, this concerns only a small part of the decay, and has little influence on the numbers which are used in the experiments. These are the time $T$ and the rate $\Gamma$, that we will discuss in the next section, and that we have computed in Table \ref{converge}, with the program {\tt converge.py}. They still grow with $n$, but very slowly. For different gradients the changes are bigger, for the enriched crystal.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
cluster size $n$&1&3&4&5&6&7&8\\
\hline
$11.55\%$: $T$ (ms)&$16.7$&$16.9$&$16.9$&$17.0$&$17.1$&$17.1$&$17.2$\\
\hline
$73.1\%$: $\Gamma$ (s$^{-1}$)&$252.3$&$251.7$&$251.8$&$252.2$&$252.6$&$252.7$&$252.9$\\
\hline
\end{tabular}
\medskip
\caption{\label{converge}The fitted numbers, for equal gradients, as functions of the size of the clusters, with $n=1$ being the product $P$. The statistical errors are of about $0.1$ ms and $0.5$ s$^{-1}$.}
\end{table}

We have drawn in Figure \ref{rich} the decays for the enriched crystal, with the exchanges included. These decays become slightly negative after about 11 ms. This is not surprising, since this is what happens in xenon, where the spins are not diluted either, the decay having there the form $e^{-\gamma t}\cos(\omega t+\varphi)$ at long times, see \cite{cob} and the references there.

There is some math behind this, which we believe to be interesting. For spins $\frac12$, the next term in the expansion with respect to the concentration was computed by Dzheparov and Kaganov \cite{dka}. In general, we have the following question:

\begin{question}
Does the true decay, with all the exchanges, have an exponential rate at small concentration? What is the sign of the difference between this rate and $K(f)$?
\end{question}

When $f\to0$ with $ft$ fixed, the lattice disappears, and we are led to spins placed at random in the space $\mathbb R^3$, according to a Poisson law. The product $P$ becomes there $e^{-K'(0)ft}$, for any $ft$. However, the other exchanges do not disappear in this limit, because 3 spins at distances of order $f^{-1/3}$ have comparable couplings. Thus, we can expect to have there a universal function of $ft$, whose beginning should be given by our result at first order. The existence of this function, and its behavior at long times, remain to be understood.

\section{The 2 krypton crystals}

We can now go back to the experiments. We start with the enriched crystal, where things are simpler, because the decay is close to a Gaussian, both in \cite{ma1} and in our computations. In \cite{ma1} the rate $\Gamma$ was found by approximating the decay by $e^{-\Gamma^2t^2/2}$, and by doing the same with our decays, by least squares on the first 10 ms, with equal weights on a uniform grid, we obtain:
$$\Gamma=253\ {\rm s}^{-1}\ ({\rm equal}),\qquad\Gamma=216\ {\rm s}^{-1}\ ({\rm different})$$

The measured value is $251\pm20$ s$^{-1}$, so the equal gradients are in very good agreement with the experiment, and the different ones are at almost 2 error bars. For equal gradients, the difference between our decay and the Gaussian is at most $0.024$, and the decay reaches $1/e$ after $5.7$ ms.

For natural krypton we must be more careful, because our decay is not exactly an exponential, and the result depends on what we compare. In \cite{ma1} the 2 components of the signal are separated by assuming that the central line has its theoretical share, $15.2\%$. This means approximating our decay $F$, which satisfies $F(0)=1$, by $e^{-t/T}$. Another possibility is to use $Ae^{-t/T}$ with $A$ free, after some time. The theoretical share is used in \cite{cno} too, in the discussion of the fast component, but we do not know how the time of the slow component was obtained, and we cannot reconstruct this. The results, obtained with the program {\tt fits.py}, are given in Table \ref{fits}.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|}
\hline
&equal gradients&different gradients&no exchanges\\
\hline
$e^{-t/T}$, from 0 to 60 ms&$17.2$&$20.6$&$31.4$\\
\hline
$Ae^{-t/T}$, from 15 to 60 ms&$14.2$&$16.2$&$23.1$\\
\hline
$Ae^{-t/T}$, from 10 to 60 ms&$13.1$&$15.5$&$23.3$\\
\hline
\end{tabular}
\medskip
\caption{\label{fits}The time $T$, in ms, for natural krypton, with clusters of 8 spins for equal gradients, and of 5 spins for different ones. The measured value is $17\pm3$ ms.}
\end{table}

Thus, with the first choice we have a very good agreement with the experiment, for equal gradients, and with the other ones we are at the limit of the error bars, or slightly below. For different gradients we are inside the error bars, or close to them, for all the choices. What is clear is that without exchanges there is no agreement. In the last 2 cases the constant $A$ is between $1.1$ and $1.4$, and the difference between our decay and $Ae^{-t/T}$ is at most $0.023$, in the region which is used.

\begin{figure}[h]
\begin{tikzpicture}[xscale=.17,yscale=2.4]
\fill[brown!25] (0,0)--(60,-1.861)--(60,-1.303)--cycle;
\draw[brown,thick] (0,0)--(60,-1.533);
\draw[->] (0,-1.95)--(64,-1.95) node[right]{\small$t$ (ms)};\draw[->] (0,-1.95)--(0,.2) node[right]{\small$F(t)$};
\foreach \x in {10,20,...,60}{\draw (\x,-1.97)--(\x,-1.93);\node[below] at (\x,-1.97){\small\x};}
\foreach \y/\t in {0/1,-.301/0.5,-.699/0.2,-1/0.1,-1.301/0.05,-1.699/0.02}{\draw (-.3,\y)--(.3,\y);\node[left] at (-.3,\y){\small\t};}
\draw[magenta,very thick] plot[smooth] coordinates {(0,-0)(5,-0.052)(10,-0.189)(15,-0.373)(20,-0.559)(25,-0.722)(30,-0.869)(35,-1.014)(40,-1.148)(45,-1.261)(50,-1.367)(55,-1.482)(60,-1.608)};
\draw[blue,very thick] plot[smooth] coordinates {(0,-0)(5,-0.037)(10,-0.139)(15,-0.285)(20,-0.444)(25,-0.588)(30,-0.714)(35,-0.837)(40,-0.963)(45,-1.084)(50,-1.196)(55,-1.305)(60,-1.432)};
\draw[gray,dashed,thick,domain=0:29.5,samples=40] plot (\x,{-.0021476*\x*\x});
\node[blue,right] at (27,-.55){\small different gradients};\node[magenta,right] at (60.3,-1.64){\small equal};\node[gray,left] at (27,-1.6){\small Gaussian};
\end{tikzpicture}
\caption{\label{compare}The decays for natural krypton, with the same clusters as in Table \ref{fits}, and the experimental exponential, with $T=17\pm3$ ms. The Gaussian is the one having the same second moment as the magenta curve.}
\end{figure}

There is one more test which can be made, by using the criterion from \cite{cno}. It is said there that a mixture of a Gaussian and of an exponential can only agree with the echoes when the exponential part is at least $50\%$. We have approximated our decay by such a mixture, with the program {\tt mixture.py}, with both parts having the same time to reach $1/e$, as it is the case there, and we obtain an exponential part of $50\%$ for equal gradients, and of $51\%$ for different gradients. With 2 different times the exponential part is a bit smaller, $37\%$-$38\%$. So, we are at the limit of what is asked for, without having put anything by hand.

Our decay for natural krypton does start like a Gaussian, and differs from $e^{-t/T}$ by up to $0.14$, during the first 10 ms. Since the central line has $15.2\%$ of the signal, this means $2\%$ of the signal, in a region where the other component is still present, and it is not clear whether such a deviation can be seen on the data from \cite{cno}. We believe that looking for this rounded beginning, with a better precision, would be the best test of the present theory.

Let us discuss now the gradients. With the model in section 4, where the gradients are $a+G\langle r,v\rangle$ with $a$ big, the program {\tt slopes.py} gives the results in Table \ref{slopes}. We can see that in order to change the decay, the difference between the gradients of neighboring nuclei must be at least of order $100$ s$^{-1}$, and that the 2 crystals react in a similar way. The data for the enriched crystal favor the small values of $G$, but even $G=1000$ s$^{-1}$ is only at $1.3$ error bars from the measured value, and so cannot be excluded. For defects at distance of a few hundreds of atoms, as suggested by the computations in section 12, the slope is of order $10$ s$^{-1}$ or less, and the gradients can be considered as being equal.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
slope $G$ (s$^{-1}$)&0&30&100&300&1000&10000\\
\hline
$73.1\%$: $\Gamma$ (s$^{-1}$)&252&251&250&242&226&216\\
\hline
$11.55\%$: $T$ (ms)&16.9&17.2&17.9&19.0&19.9&20.2\\
\hline
\end{tabular}
\medskip
\caption{\label{slopes}The influence of a slope in the gradients, with clusters of 4 spins, and with $G$ being the change for a displacement by the distance between neighbors. The times are for $e^{-t/T}$, from 0 to 60 ms.}
\end{table}

Finally, we can use the theory for predicting what happens for the other concentrations. In Table \ref{all}, which comes from the program {\tt shapes.py}, we give the time needed to reach $1/e$, and the parameters for the best approximation by $e^{-(t/T)^\beta}$, in the region where the decay is bigger than $0.03$. The exponent $\beta$, which is 1 for an exponential, and 2 for a Gaussian, is drawn in Figure \ref{beta}, as function of the concentration.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$f$&0.05&0.1155&0.25&0.4&0.55&0.731&1\\
\hline
time to $1/e$ (ms)&35.1&16.7&10.1&7.9&6.6&5.7&4.8\\
\hline
$T$ (ms)&37.5&17.7&10.2&7.8&6.5&5.6&4.8\\
\hline
$\beta$&1.04&1.38&1.86&1.98&2.03&2.07&2.08\\
\hline
\end{tabular}
\medskip
\caption{\label{all}The decay for all concentrations, for equal gradients, with clusters of 8 spins for the 2 krypton crystals, and of 5 spins for the other ones.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[xscale=11,yscale=3]
\draw[->] (0,.85)--(1.08,.85) node[right]{\small$f$};\draw[->] (0,.85)--(0,2.3) node[right]{\small$\beta$};
\foreach \x in {.2,.4,.6,.8,1}{\draw (\x,.835)--(\x,.865);\node[below] at (\x,.835){\small$\x$};}
\foreach \y in {1,1.5,2}{\draw (-.006,\y)--(.006,\y);\node[left] at (-.006,\y){\small$\y$};}
\draw[gray,dashed] (0,1)--(1.03,1);\draw[gray,dashed] (0,2)--(1.03,2);\draw[brown,dashed] (.539,.85)--(.539,2.2);
\draw[blue,thick] plot coordinates {(.02,1.021)(.05,1.083)(.1155,1.433)(.2,1.716)(.25,1.808)(.3,1.869)(.4,1.941)(.5,1.981)(.55,1.995)(.6,2.006)(.731,2.026)(.85,2.036)(1,2.043)};
\foreach \x/\y in {.05/1.036,.1155/1.378,.25/1.859,.4/1.981,.55/2.029,.731/2.066,1/2.080}{\fill[magenta] (\x,\y) ellipse(.007 and .0257);}
\node[right] at (.13,1.37){\small natural krypton, 1976};\node[below] at (.76,1.97){\small enriched krypton, 1986};\node[brown,right] at (.545,1.2){\small first zeros of the product};
\node[gray,above] at (.33,1){\small exponential};\node[gray,above] at (.2,2){\small Gaussian};
\end{tikzpicture}
\caption{\label{beta}The exponent $\beta$ as function of the concentration, for the product $P$ (line), and with the other exchanges (dots).}
\end{figure}

So, when passing from natural krypton to enriched krypton the decay becomes only $2.9$ times faster, and not $6.3$ times faster, as it would be the case for an exponential with rate proportional to $f$, and its shape changes from almost exponential to Gaussian. Most of the change happens below $f=0.3$, and a sample with $f$ between $0.02$ and $0.05$, obtained by mixing natural krypton with a spinless isotope, would have an almost clean exponential decay. At the other end, the decay in pure krypton-83 should be close to a Gaussian too, with the time to reach $1/e$ being about 4.8 ms. As a conclusion, we can formulate:

\begin{theorem}\label{crystals}
For equal gradients, the product $P$ has the following properties:
\begin{enumerate}
\item For natural krypton it has an exponential rate, which is $1/14.2$ ${\rm ms}^{-1}$, and its line is analytic in a strip, with tails smaller than Gaussian, and with $M_4/3M_2^2<2$ for any direction of the field.

\item For enriched krypton, it vanishes for infinitely many values of $t$, for any given direction of the field, but still has an exponential rate for a polycrystal.
\end{enumerate}
\end{theorem}

\begin{proof}
The first assertions in (1) follow from Theorems \ref{explaw}, \ref{shape} and \ref{tails}, with the numerical values from Table \ref{times}. For the moments we use Theorem \ref{smallf}, with $b=1$. Let $p=u_1^2u_2^2+u_1^2u_3^2+u_2^2u_3^2$ and $q=u_1^2u_2^2u_3^2$, so that $p\leq\frac13$, and $q\geq\frac{4p-1}{9}$ by the Schur inequality. By cubic symmetry $S_2=\sum_rD(r)^2$ is an affine function of $p$, which is $8.62+14.72p$, numerically. The 12 first neighbors contribute to it with $A=6+18p$, and to $S_4=\sum_rD(r)^4$ with $A'=\frac92+27p+\frac{729}{2}p^2-1134q$, and for the other sites $D(r)^2\leq\frac12$. Thus $S_4\leq A'+\frac12(S_2-A)$, and this gives $S_4/S_2^2\leq0.24$, with the maximum of our bound being at $p=\frac14$. Since $\mu_4/3f\mu_2^2\simeq4.29$, the ratio in Theorem \ref{smallf} is at most $1+3.29\cdot0.24<2$. Regarding (2), the minimum of $g_2$ being about $-0.854$, at $f=0.731$ the function $1-f+fg_2$ takes negative values, and so vanishes at some $s_0>0$. For a site with $D(r)\neq0$ the corresponding factor of $P(t)$ vanishes at $t=s_0/|D(r)|$, and these numbers go to infinity with $r$. The last assertion is Theorem \ref{powder}.
\end{proof}

\section{Spins in hot krypton}

Above 80 K the atoms of krypton start to move, by jumping into the empty places of the crystal, and everything changes. In this region the central line becomes narrow, and its width is used in \cite{cno}, \cite{ma1} for measuring how fast the atoms move. This is possible thanks to 2 numerical factors, $6.25$ and $5.96$, computed by Fedders \cite{fed} for spin $\frac92$, which are both well visible on the data. We will compute here these factors, for any spin.

The general principle is that, when a Hamiltonian $V$ fluctuates fast around 0, with correlation time $\tau$ smaller than all the other times involved, the operators relax according to a semigroup $e^{-t\mathcal L}$, with $\mathcal L$ being positive, and for an operator $A$ we have the following number, where the bar is the average over the fluctuations:
$$\Gamma(A)=\frac{\langle\mathcal LA,A\rangle}{\langle A,A\rangle}=\tau\,\frac{\overline{tr(|[V,A]|^2)}}{tr(|A|^2)}$$

This is the usual second order computation. The decay $\langle e^{-t\mathcal L}A,A\rangle/\langle A,A\rangle$ is in general a mixture of exponentials, and $\Gamma(A)$ is its initial rate, which is the average of the rates involved. When $A$ is an eigenvector of $\mathcal L$, the decay is an exponential, with rate $\Gamma(A)$. For $A=I^z$ we obtain the rate $1/T_1$, and for $A=C$ we obtain the rate $1/T_2$ of the central line, with the other lines being separated from it by the static gradients, by much more than the relaxation rates.

We first discuss the gradients. The vibrations of the atoms create fluctuating gradients, whose interaction with a nucleus is $V=\sum_{ab}q_{ab}I_aI_b$, with $q$ being a random real symmetric matrix, of trace 0. The frequencies of the vibrations are much bigger than those of the spins, so that the above formula applies for $T_1$ too. We assume that the law of $q$ is invariant under rotations. For the relaxation of such nuclei, with any half-integer spin, see also Fur\'o, Halle and Wong \cite{fhw}.

\begin{theorem}\label{hotone}
For fast isotropic fluctuations of the gradients, and for spins $I=N-\frac12$ with $N\geq2$, the relaxation times satisfy
$$\frac{T_1}{T_2}=\frac{N^2}{4}$$
with $T_2$ being the one of the central line. For krypton this ratio is $\frac{25}{4}=6.25$.
\end{theorem}

\begin{proof}
With $S_{ab}=\frac12(I_aI_b+I_bI_a)-\frac{X}{3}\delta_{ab}$, where $X=I(I+1)$, we have by invariance, up to a scalar, $\Gamma(A)=\sum_{ab}tr(|[S_{ab},A]|^2)/tr(|A|^2)$. Also by invariance, $\mathcal L$ is a scalar on the span of $I^x,I^y,I^z$, and the operators of weight 1 which commute with the static gradient are the multiples of $C$. Thus both decays are exponentials, and it remains to compute their rates. It is well-known that the sum of squares $\sum_{ab}S_{ab}^2$ is the scalar $\kappa=\frac{2}{3}X\big(X-\frac34\big)$.

For $A=I^z$ we decompose the space of the operators $S_{ab}$ into components of weight $q=-2,\ldots,2$ with respect to $I^z$. These have the same contribution $\frac{\kappa}{5}$ to the sum of squares, and get multiplied by $-q$ when taking the commutator with $I^z$. Since $tr(|I^z|^2)=\frac{X}{3}$, we obtain:
$$\Gamma(I^z)=\frac{\kappa}{5}(4+1+0+1+4)\cdot\frac{3}{X}=4\left(X-\frac34\right)$$

For $A=C$, which is the matrix unit between the levels $\pm\frac12$, we obtain by expanding the square:
$$\Gamma(C)=2\kappa-2\sum_{ab}\Big\langle\frac12\Big|S_{ab}\Big|\frac12\Big\rangle\Big\langle-\frac12\Big|S_{ab}\Big|-\frac12\Big\rangle$$
On the levels $\pm\frac12$ the diagonal entries of the matrix $S_{ab}$ are $\lambda(-\frac12,-\frac12,1)$ for $a=b$, with $\lambda=\frac14-\frac{X}{3}$, and 0 otherwise. Thus the sum is $\frac32\lambda^2=\frac16\big(X-\frac34\big)^2$, and we obtain:
$$\Gamma(C)=\left(X-\frac34\right)\left[\frac{4X}{3}-\frac13\left(X-\frac34\right)\right]=\left(X-\frac34\right)\left(X+\frac14\right)$$
Since $X+\frac14=N^2$, the quotient $\Gamma(C)/\Gamma(I^z)$ is $\frac{N^2}{4}$, as claimed.
\end{proof}

For spin $\frac32$ the ratio is 1, and for bigger spins the central line relaxes faster than the magnetization. In krypton, close to the melting temperature, the experiments in \cite{cno}, \cite{ma1} show that the decay time of the central line is $T_1/6.25$, and the agreement is so precise, for crystals of various purities, that this is used in \cite{ma1} for concluding that $T_1$ only comes from gradients.

The second factor comes from the magnetic couplings, which fluctuate when the atoms jump. Without gradients, the whole line relaxes with rate $\Gamma(\sum_iI_i^+)$. When there are static gradients, and the atoms jump faster than the frequencies coming from these gradients, but slower than the frequency of the field, all the exchanges are allowed, but what we see is the central line only. The result here is as follows:

\begin{theorem}\label{hottwo}
For fast fluctuations of the magnetic couplings, the initial rate of the central line is the one of the whole line without gradients, multiplied by the factor
$$\Phi_N=\frac{2N^2+3}{9}+\frac{4N}{3(4N^2-1)}$$
which for krypton is $\Phi_5=\frac{1769}{297}=5.956\ldots$
\end{theorem}

\begin{proof}
For different pairs the commutators are orthogonal, so that in both cases we must compute a second moment, with all the exchanges being kept. For the central line this is the number $\mu$ in Theorem \ref{samemoment}, and for the whole line this is $\frac94\cdot\frac{I(I+1)}{3}=\frac{3(4N^2-1)}{16}$, by Theorem \ref{vanvleck} and its proof. Thus the factor is
$$\Phi_N=\frac{16}{3(4N^2-1)}\left[\frac{(4N^2-1)(2N^2+3)}{48}+\frac{N}{4}\right]$$
which gives the formula in the statement. For $N=5$ we obtain $\frac{53}{9}+\frac{20}{297}=\frac{1769}{297}$.
\end{proof}

In \cite{ma1} this factor is seen directly. When the temperature is raised, and the frequency of the jumps passes that of the gradients, at about 85 K, the decay rate of the central line makes a jump, and without the factor $5.96$ the 2 sides cannot be described by the same law for the motion of the atoms. From our point of view, what happens is that the distant lines in Theorem \ref{samemoment}, invisible in the cold crystal, start to count.

Regarding now the decay itself, for a single pair of spins this is not an exponential. We have here the following result, with the jumps being faster than the frequencies coming from the static gradients, and with the relaxation being slower than them:

\begin{proposition}\label{single}
For $2$ spins $I=N-\frac12$ with $N\geq2$, with different static gradients, and with their magnetic coupling fluctuating fast, the decay of the central line is, with $\kappa$ being a constant,
$$F(t)=\frac{1}{N}\sum_{m=1/2}^Ie^{-\kappa\lambda_mt},\qquad\lambda_m=m^2+\frac{2N^2-1}{8}\big(I(I+1)-m^2\big)+\frac{N^2}{4}\,\delta_{m,1/2}$$
and for krypton the numbers $16\lambda_m$ are $2505,2241,1913,1421,765$, with average $1769$.
\end{proposition}

\begin{proof}
With $h=H_{12}/D$, we must look at the operators $[h,[h,A]]$, projected on the span of the matrix units whose 2 levels have equal squares, at each site, which are those commuting with the static gradients. Let $c$ be the central matrix unit, $E_m$ be the projection on the level $m$, and $C_m=c\otimes E_m+E_m\otimes c$. Since $h$ preserves the total spin in the direction of the field, on the left and on the right, and since the levels can only change sign, $c\otimes E_m$ can only go to a combination of itself, and of $E_m\otimes c$. Thus $C_m$ is an eigenvector, and it remains to compute its eigenvalue.

The terms $I^z_1I^z_2$ contribute with $m^2$. The squares of the exchanges, acting on the left on the levels $(\frac12,m)$, and on the right on the levels $(-\frac12,m)$, contribute with the following quantity, where $X=I(I+1)$, and where $N^2-1$ and $N^2$ come from $I^+,I^-$ acting on the first site:
$$\frac{1}{16}\big[(N^2-1)+N^2\big]\big[(X-m(m-1))+(X-m(m+1))\big]=\frac{2N^2-1}{8}(X-m^2)$$
Finally, when $m=\pm\frac12$ an exchange on one side only takes $c\otimes E_m$ to $E_m\otimes c$, with coefficient $\frac{N^2}{4}$, and this gives the formula in the statement. Since the operators $C_m$ are orthogonal, with the same norm, and $C$ is their sum, we obtain the formula of $F$.
\end{proof}

In a crystal each nucleus meets many other nuclei, in various levels, before relaxing, and it is reasonable to expect that the numbers $\lambda_m$ get replaced by their average, which is $\frac{1769}{16}$. This would give a single exponential, with the rate in Theorem \ref{hottwo}, in agreement with what is seen in \cite{ma1}, but we do not have a proof for this.

\begin{table}[h]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
spin $I$&$\frac12$&$\frac32$&$\frac52$&$\frac72$&$\frac92$\\[2pt]
\hline
$T_1/T_2$, from gradients&&$1$&$\frac94$&$4$&$\frac{25}{4}$\\[2pt]
\hline
$\Phi_N$, from magnetic couplings&$1$&$\frac75$&$\frac{257}{105}$&$\frac{751}{189}$&$\frac{1769}{297}$\\[2pt]
\hline
\end{tabular}
\medskip
\caption{\label{hot}The 2 factors for hot crystals, for all spins up to $\frac92$.}
\end{table}

The values for all spins up to $\frac92$ are in Table \ref{hot}, and they were checked with the program {\tt hot.py}, by using matrices, along with the rates in Proposition \ref{single}. For $N$ big both factors grow as $N^2$, namely $\frac{N^2}{4}$ and $\frac{2N^2}{9}$. In particular for xenon-131, which has spin $\frac32$, the first factor is 1, and for germanium-73 the factors are the same as for krypton.

\section{Defects and stacking faults}

The other component of the decay, with time $0.58$ ms in natural krypton, comes from the gradients themselves. As explained in \cite{cno}, it gives the half-width $1.45\cdot10^3$ s$^{-1}$ for the gradient $a$, which means that the distance $2a$ between consecutive lines is of order $460$ Hz. It is natural to ask what this means, in terms of deformations of the crystal. For this purpose we need the gradient created by a pair of atoms.

Consider 2 atoms of krypton, at distance $R$. The electrons are slightly deformed by the interaction, and there is a gradient at each nucleus, symmetric around the line joining them. We denote by $q(R)$ the distance $2a$ between consecutive lines that this would produce, in Hz, when the field is on this line. We have computed $q(R)$ with the quantum chemistry program PySCF \cite{pys}, at the level of second order perturbation theory, with the value $0.259$ barn for the quadrupole moment \cite{kps}. The results are given in Table \ref{gradients}. In the crystal we assume that the gradients are additive, which is only an approximation, studied for xenon in \cite{hlv}, and so the values below are approximate.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
$R$ (\AA)&3.8&4.0&4.2&4.5&5.0&5.67&6.55&7.5\\
\hline
double&$-138.7$&$-73.5$&$-36.7$&$-10.2$&$2.2$&$2.8$&$1.3$&$0.5$\\
\hline
triple&$-114.1$&$-52.6$&$-19.8$&$0.9$&$6.7$&$4.1$&$1.6$&$0.6$\\
\hline
quadruple&$-101.0$&$-43.3$&$-13.3$&$4.8$&$8.6$&$4.8$&$1.8$&$0.7$\\
\hline
\end{tabular}
\medskip
\caption{\label{gradients}The gradient $q(R)$ created by a pair of atoms of krypton, in kHz, for 3 sets of basis functions, of increasing size.}
\end{table}

The gradient is negative at the distances of the first neighbors, where the repulsion between the electrons matters, and positive at bigger distances, where we have van der Waals forces. The values for the first neighbors are not very precise, because the 2 effects are of the same size there. In a perfect cubic crystal the contributions of the neighbors cancel, and when the crystal is stretched along a diagonal of the cube by a factor $1+\varepsilon$ we obtain, by using these values:
$$2a\simeq1.5\cdot10^6\,\varepsilon\ {\rm Hz}$$

Thus $460$ Hz corresponds to $\varepsilon\simeq3\cdot10^{-4}$. This is the typical deformation of the samples in \cite{cno}, according to this computation. Since atoms adjacent to a defect are displaced much more than this, we conclude, as in \cite{cno}, \cite{ma1}, that most of the nuclei are quite far from the defects. For instance, for a dislocation the deformation at distance $R$, in units of the distance between neighbors, is of order $\frac{1}{2\pi R}$, which gives $R\simeq500$. The change of the gradient from a neighbor to another is of order $\frac{a}{R}$, which means a few s$^{-1}$, and this is in agreement with the assumption of equal gradients.

Another information comes from the shape of the distribution of the gradients. The theory here is well-known, see Stoneham \cite{sto}, and can be summarized as follows:

\begin{theorem}\label{stable}
Consider defects placed at random in $\mathbb R^q$, according to a Poisson law of density $\rho$, each of them creating at the origin a field $\pm k(\omega)/|x|^p$, with random sign, with $k$ bounded, and with $p>q/2$. Then the total field follows a symmetric stable law of index $q/p$,
$$\mathbb E(e^{it\xi})=\exp\big(-c\rho|t|^{q/p}\big)$$
with $c$ depending only on $k,p,q$. In particular for $p=q=3$ we have a Cauchy law.
\end{theorem}

\begin{proof}
By the Campbell formula, the logarithm of $\mathbb E(e^{it\xi})$ is $-\rho\int(1-\cos(tk(\omega)|x|^{-p}))dx$, and by setting $x=|t|^{1/p}y$ we obtain $|t|^{q/p}$, times an integral which does not depend on $t$. This integral converges at infinity because $2p>q$, and at 0 because the function is bounded.
\end{proof}

The point defects, such as vacancies and impurities, create deformations decreasing as $|x|^{-3}$, and so we obtain a Cauchy law for the gradients, that is, a Lorentzian. This is the same computation as in sections 7-8, with the spins replaced by defects. As for the dislocations, these are lines, creating deformations decreasing as $|x|^{-1}$ in the orthogonal plane, so $q=2$ and $p=1$. This is the limiting case of the theorem, where the index is 2, and where the integral diverges logarithmically, so that there is no limiting law. But if we only consider the dislocations up to distance $R$, and we divide the field by $\sqrt{\log R}$, the above computation gives in the limit $R\to\infty$ the function $\exp(-\frac12\rho t^2\int k^2d\omega)$, and so a Gaussian law. Now the shape of the echo measured in \cite{cno} fits neither a Gaussian law, nor a Lorentzian, but is closer to the Gaussian, and this suggests that the gradients come mainly from dislocations, or from other extended defects, rather than from a small number of isolated point defects. The same conclusion is reached in \cite{ma1}.

There is one more type of defect, which is particularly interesting for krypton, namely the stacking faults. The cubic crystal is obtained by stacking triangular layers, in the order $ABCABC\ldots$, and the energy needed for changing this order is very small, as discussed in \cite{tlo}. Hexagonal parts are seen in crystals grown from the vapor \cite{sso}, and in crystals under pressure \cite{ros}, whose proportion grows from $20\%$ to $35\%$ between 20 and 100 GPa. Kirsz, Iwasaki and Ackland \cite{kia} argue that what one sees there are stacking faults, whose number grows with the pressure, rather than a transition. Finally, in the experiments with X-ray lasers \cite{mo1}, \cite{mo2}, krypton is caught while it freezes, and the crystals contain many faults, which were described in \cite{mo2} by 2 probabilities.

We call a layer cubic if the 2 layers next to it are in different positions, and hexagonal if they are in the same position. We set $h_i=0$ in the first case and $h_i=1$ in the second one. We assume here that the field gradients are sums over pairs of atoms, as before, and we denote by $G_i$ the gradient at an atom of the layer $i$, in the direction orthogonal to the layers.

\begin{proposition}
For rigid layers, with the same geometry as in the cubic crystal, the gradient at any atom is symmetric around the axis orthogonal to the layers, and is given by
$$G_i=\sum_{k\geq2}u_k\big(\delta_{i,i+k}+\delta_{i,i-k}-2\delta_k\big)$$
with $\delta_{ij}=1$ if the layers $i,j$ are in the same position, and $\delta_{ij}=0$ otherwise, with $\delta_k=1$ if $3|k$ and $\delta_k=0$ otherwise, and with the constants $u_k$ depending only on the pair gradient. The term with $k=2$ is $u_2(h_{i-1}+h_{i+1})$.
\end{proposition}

\begin{proof}
Each of the layers, in any of the positions $A,B,C$, is invariant under the rotations of angle 120 around the axis passing through the given atom, which gives the symmetry. The contribution of a layer at height $k$ depends only on whether it is in the same position as the layer $i$, because the other 2 positions are exchanged by a reflection. By subtracting the same formula for the cubic crystal, where the gradient vanishes, we obtain the formula, with $u_k$ being the difference between the 2 contributions. The layers $i,i\pm1$ are always in different positions, so the term with $k=1$ vanishes. Finally, the layers $i,i+2$ are in the same position precisely when the layer $i+1$ is hexagonal.
\end{proof}

The constants $u_k$ decrease very quickly with $k$, the numerical values showing that already $u_3$ is about 1000 times smaller than $u_2$. So, for rigid layers the gradient counts the hexagonal layers among the 2 adjacent ones. However, the layers are not rigid. The energy of the layers at distance 2 depends on whether they are in the same position or not, and so the distance between the layers $i,i+1$, which is involved in the pairs $(i-1,i+1)$ and $(i,i+2)$, changes when the layers $i$ and $i+1$ are hexagonal. By neglecting the couplings between the various distances, we will assume that the change is by a factor $1-\eta(h_i+h_{i+1})$. With the pair potential of krypton from \cite{dam} we find $\eta\simeq6.6\cdot10^{-5}$. This is very small, but the first neighbors contribute with big numbers, which cancel for the cubic crystal only. By putting everything together, we obtain:

\begin{theorem}
Assume that the distances between the layers change as above, and that the gradient at the layer $i$ reacts only to the $2$ distances next to it. Then at first order, and by neglecting $u_k$ with $k\geq3$, the gradient at an atom of the layer $i$ is
$$G_i=A(h_{i-1}+h_{i+1})+Bh_i$$
with $A=u_2+v$ and $B=2v$, where $v=-\frac{1}{2}\eta S$, with $S$ being the derivative of the gradient with respect to a uniform stretching, orthogonal to the layers, of the cubic crystal.
\end{theorem}

\begin{proof}
We have to add the changes coming from the displacements to those for rigid layers. A uniform stretching $\varepsilon$ acts on both distances next to the layer $i$, and changes the gradient by $S\varepsilon$, so that by symmetry, and by our assumption, a change $\varepsilon$ of only one of them changes it by $S\varepsilon/2$. Thus the change of the gradient coming from the displacements is
$$-\frac{\eta S}{2}\big[(h_{i-1}+h_i)+(h_i+h_{i+1})\big]=v(h_{i-1}+2h_i+h_{i+1})$$
and by adding the term $u_2(h_{i-1}+h_{i+1})$ we obtain the result.
\end{proof}

With the values in Table \ref{gradients}, and by using the same unit as before, which is the distance $2a$ between the lines when the field is orthogonal to the layers, the program {\tt stacking.py} gives the values in Table \ref{stack}. The constant $B$ is quite stable, and equals about $-100$ Hz. The constant $A$ is a difference between terms of similar size, and the only thing that we can say is that it is small, and positive for the 2 bigger bases. Thus, what the nucleus sees is mostly whether its own layer is hexagonal. Regarding our assumptions, we can include the couplings between the distances, and the reaction of the gradient to all the distances up to the second layers. For one hexagonal layer, and with the biggest basis, this gives the gradients $-98,30,-0.3$ Hz at the layers at distance $0,1,2$, instead of $-95,32,0$ Hz, and so the corrections are smaller than the uncertainty coming from the basis.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|}
\hline
basis&$u_2$&$v$&$A$&$B$\\
\hline
double&$40$&$-53$&$-13$&$-106$\\
\hline
triple&$65$&$-50$&$14$&$-101$\\
\hline
quadruple&$79$&$-47$&$32$&$-95$\\
\hline
\end{tabular}
\medskip
\caption{\label{stack}The constants for the gradients coming from hexagonal layers, in Hz.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[xscale=.62,yscale=.52]
\foreach \X/\L/\n in {0/{0,1,2,0,2,1,0,2}/{one hexagonal layer},11/{0,1,2,0,2,0,1,2}/{2 hexagonal layers}}{
\foreach \p [count=\k] in \L {
\ifnum\p=0\def\colo{magenta}\fi\ifnum\p=1\def\colo{blue}\fi\ifnum\p=2\def\colo{brown}\fi
\foreach \i in {0,...,4}{\fill[\colo!70] (\X+\i+\p/3,\k*.95) circle(.27);}}
\node at (\X+2.3,-.1){\small\n};}
\foreach \k/\t in {3/A,4/B,5/A}{\node[right] at (5.2,\k*.95){\small$\t$};}
\foreach \k/\t in {3/A,4/{A+B},5/{A+B},6/A}{\node[right] at (16.2,\k*.95){\small$\t$};}
\end{tikzpicture}
\caption{\label{stacks}The gradients near one hexagonal layer, and near 2 consecutive ones. The layers with no label have gradient 0.}
\end{figure}

In Figure \ref{stacks} we have the gradients for the 2 basic types of faults. The first one is called twinning, and the gradients are there $A,B,A$. The second one is the usual stacking fault, with 2 consecutive hexagonal layers, and the gradients are there $A,A+B,A+B,A$. In both cases the nuclei in the hexagonal layers have big negative gradients, and so the proportion of such nuclei gives the proportion of hexagonal layers.

Regarding now the possible experiments, the central line does not see the gradients, at first order, and one must look at the other lines. For a crystal with the layers orthogonal to the field, these are at distances $G,2G,3G,4G$ from the center, for a nucleus with gradient $G$. Our gradients are about 10 times bigger than the width of the central line, but 5 times smaller than the gradients found in \cite{cno}, coming from other defects. So, we cannot expect to see them in such samples, and crystals with deformations well below $7\cdot10^{-5}$ would be needed. On the other hand, the proportion of hexagonal layers can be big, for instance for the crystals grown in special conditions, or under pressure. At high pressure the gradients will also be much bigger, but so will be the effect of the deformations. In \cite{mo2} the width of the X-ray peaks can be explained either by twinning, with a probability decreasing from $0.2$ to $0.05$, or by stacking faults, with a probability decreasing from $0.05$ to between $0.02$ and $0.03$, and this is not decided there. Mixtures of the 2 types of faults are possible too. Now for faults which are isolated, each twin contributes with one hexagonal layer, and each stacking fault with 2 of them, so at the beginning the proportion of hexagonal layers is about $20\%$ in the first case, and about $10\%$ in the second case. Thus, the nuclei of krypton could distinguish, at least in principle, between these 2 possibilities.

Seeing the gradients $A,B$ in well-annealed crystals, or computing them for the stackings found under pressure, are interesting questions. If the layers are hexagonal independently, with probability $p$, the values $0,A,2A,B,A+B,2A+B$ appear with probabilities which are products of those for $h_{i-1},h_i,h_{i+1}$, and in general the natural framework is that of the Ising type models for the stackings of krypton discussed in \cite{tlo}.


\begin{thebibliography}{99}
\baselineskip=13pt
\bibitem{abr}A. Abragam, The principles of nuclear magnetism, Oxford Univ. Press (1961).
\bibitem{aki}L. Albert and M.K.H. Kiessling, Order and chaos in some deterministic infinite trigonometric products, {\em J. Stat. Phys.} {\bf 168} (2017), 595--619.
\bibitem{and}P.W. Anderson, Concentration broadening from randomly distributed dipoles, {\em Phys. Rev.} {\bf 82} (1951), 342.
\bibitem{chk}E.A. Chekhovich, M. Hopkinson, M.S. Skolnick and A.I. Tartakovskii, Suppression of nuclear spin bath fluctuations in self-assembled quantum dots induced by inhomogeneous strain, {\em Nat. Commun.} {\bf 6} (2015), 6348.
\bibitem{cob}Claude Opus and Teo Banica, Spins, isotopes and hidden couplings in xenon crystals, \href{https://zenodo.org/records/25885518}{\mbox{zenodo:25885518}} (2027).
\bibitem{cno}D.F. Cowgill and R.E. Norberg, Pulsed NMR studies of self-diffusion and defect structure in liquid and solid krypton, {\em Phys. Rev. B} {\bf 13} (1976), 2773--2781.
\bibitem{dam}A.K. Dham, A.R. Allnatt, W.J. Meath and R.A. Aziz, The Kr-Kr potential energy curve and related physical properties, {\em Mol. Phys.} {\bf 67} (1989), 1291.
\bibitem{dfe}D.A. Drabold and P.A. Fedders, Dipolar broadening in magnetically diluted lattices, {\em Phys. Rev. B} {\bf 37} (1988), 3440--3447.
\bibitem{dka}F.S. Dzheparov and I.V. Kaganov, Resonance line shape in a magnetically diluted system of an arbitrary dimensionality, {\em JETP Lett.} {\bf 75} (2002), 259--263.
\bibitem{dlk}F.S. Dzheparov, A.A. Lundin and T.N. Khazanovich, Magnetic-resonance line shape in magnetically diluted solids with spatial correlation and inhomogeneous broadening, {\em Sov. Phys. JETP} {\bf 65} (1987), 314--321.
\bibitem{fed}P.A. Fedders, Effects of large first-order static quadrupole splittings on $1/2\to-1/2$ exponential spin-resonance decay rates, {\em Phys. Rev. B} {\bf 13} (1976), 2768--2772.
\bibitem{fha}D. Freude and J. Haase, Quadrupole effects in solid-state nuclear magnetic resonance, in ``NMR Basic Principles and Progress'' {\bf 29}, Springer (1993), 1--90.
\bibitem{fhw}I. Fur\'o, B. Halle and T.C. Wong, Spin relaxation of $I>1$ nuclei in anisotropic systems I: two-dimensional quadrupolar echo Fourier spectroscopy, {\em J. Chem. Phys.} {\bf 89} (1988), 5382--5397.
\bibitem{hlv}M. Hanni, P. Lantto and J. Vaara, Pairwise additivity in the nuclear magnetic resonance interactions of atomic xenon, {\em Phys. Chem. Chem. Phys.} {\bf 11} (2009), 2485--2496.
\bibitem{kol}K. Kambe and J.F. Ollom, Dipolar broadening of the central line of a magnetic resonance for half-integral spin, {\em J. Phys. Soc. Japan} {\bf 11} (1956), 50--52.
\bibitem{kps}V. Kell\"o, P. Pyykk\"o and A.J. Sadlej, Nuclear quadrupole moments of Kr and Xe from molecular data, {\em Chem. Phys. Lett.} {\bf 346} (2001), 155.
\bibitem{kia}M. Kirsz, A. Iwasaki and G.J. Ackland, Calculations of the krypton phase diagram and novel plasticity, \href{https://arxiv.org/pdf/2608.06118}{\mbox{arxiv:2608.06118}}.
\bibitem{kab}C. Kittel and E. Abrahams, Dipolar broadening of magnetic resonance lines in magnetically diluted crystals, {\em Phys. Rev.} {\bf 90} (1953), 238.
\bibitem{ma1}E.I. Madaras and R.E. Norberg, $^{83}$Kr in solid krypton I: defects and diffusion, {\em Phys. Rev. B} {\bf 33} (1986), 5999.
\bibitem{ma2}E.I. Madaras and R.E. Norberg, $^{83}$Kr in solid krypton II: rotating-frame relaxation and spectral diffusion, {\em Phys. Rev. B} {\bf 33} (1986), 6015.
\bibitem{mo1}J. M\"oller, A. Schottelius, M. Caresana, U. Boesenberg, C. Kim et al., Crystal nucleation in supercooled atomic liquids, {\em Phys. Rev. Lett.} {\bf 132} (2024), 206102.
\bibitem{mo2}J. M\"oller et al., Femtosecond X-ray cross-correlation analysis of disordered crystals forming in a supercooled atomic liquid, {\em IUCrJ} {\bf 12} (2025), 462--471.
\bibitem{pss}A.M. Panich, N.A. Sergeev and I. Shlimak, Long-lived spin echoes in a magnetically dilute system: an NMR study of Ge single crystals, {\em Phys. Rev. B} {\bf 76} (2007), 155201.
\bibitem{pbr}F.A. Perras and D.L. Bryce, Theoretical study of homonuclear $J$ coupling between quadrupolar spins: single-crystal, DOR, and $J$-resolved NMR, {\em J. Magn. Reson.} {\bf 242} (2014), 23--32.
\bibitem{ros}A.D. Rosa et al., Martensitic fcc-hcp transformation pathway in solid krypton and xenon and its effect on their equations of state, {\em Phys. Rev. B} {\bf 105} (2022), 144103.
\bibitem{sso}I.T. Steinberger, Y. Sonnenblick and Z.H. Kalman, Growth and crystal structures of solid xenon and krypton, {\em J. Cryst. Growth} {\bf 58} (1982), 143--151.
\bibitem{sto}A.M. Stoneham, Shapes of inhomogeneously broadened resonance lines in solids, {\em Rev. Mod. Phys.} {\bf 41} (1969), 82.
\bibitem{pys}Q. Sun, X. Zhang, S. Banerjee, P. Bao, M. Barbry et al., Recent developments in the PySCF program package, {\em J. Chem. Phys.} {\bf 153} (2020), 024109.
\bibitem{tlo}Teo Lynx and Claude Opus, On the cubic structure of neon crystals, \href{https://zenodo.org/records/25911743}{\mbox{zenodo:25911743}} (2027).
\bibitem{vvl}J.H. Van Vleck, The dipolar broadening of magnetic resonance lines in crystals, {\em Phys. Rev.} {\bf 74} (1948), 1168.
\bibitem{yli}W. Yang and R.B. Liu, Quantum many-body theory of qubit decoherence in a finite-size spin bath, {\em Phys. Rev. B} {\bf 78} (2008), 085315.
\end{thebibliography}
\end{document}